\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.14in,textheight=8.73in,centering,
  headheight=15pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Distinct distances determined by planar sets in general position},
 pdfauthor={David Avezzano},pdfsubject={Discrete geometry},
 pdfkeywords={distinct distances, general position, crescent configurations}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\makeatletter
\def\ps@paper{%
  \def\@oddhead{\vbox{\hbox to \textwidth{\footnotesize
     \textsc{Distinct distances in general position}\hfil
     \itshape\leftmark}\vskip 4pt\hrule height .35pt}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\small\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\running}[1]{\markboth{#1}{#1}}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ax}[1]{\texttt{#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\texttt{doi:#1}}
\newcommand{\navline}[2]{\noindent\hyperref[#1]{\textbf{\ref*{#1}}\quad
 #2\hfill\pageref*{#1}}\par}
\begin{document}
\pagestyle{paper}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Distinct distances determined by\\[3pt]
planar sets in general position\par}
\vspace{10pt}
{\large David Avezzano\par}
\smallskip
{\small 20 December 2026\par}
\end{center}
\begin{abstract}
Let $h(n)$ be the minimum number of distinct distances determined by $n$ points in the Euclidean plane with no three collinear and no four concyclic. We give a proposed proof of $h(n)/n\to\infty$, the assertion in Erd\H{o}s problem 98. Under a linear upper bound on the distance count, we find a positive fraction of the points that, after rescaling, satisfy a uniform bound on the number of close pairs over a range of shrinking radii. We then count nearly collinear triangles at many widths. Comparing the possible images of a fourth point gives a contradiction. In particular, only finitely many sizes of planar crescent configurations can occur. The exact maximum remains undetermined.
\end{abstract}
\begingroup\small
\noindent\textbf{Contributions and verification.}
David Avezzano chose the research directions, supervised the work and
made the decisions about which arguments to pursue and present.
AI agents developed substantial parts of the mathematics, wrote most of
the text, produced the Lean formalization and wrote code for verification.
OpenAI Codex helped prepare this article and run the checks.
A separate Lean proof gives the main theorem and its stated
consequences by a related route. Its checks do not certify the exposition line by line.
No independent human review is claimed.
\par\endgroup
\medskip\hrule height .4pt
\running{The distance question}
\section{The distance question}\label{sec:main}
For a finite set $P\subset\mathbb R^2$, put
\[
  \mathcal D(P)=\{\|x-y\|:x,y\in P,\ x\ne y\},\qquad
  D(P)=|\mathcal D(P)|.
\]
Throughout, \emph{general position} means that no three distinct points
are collinear and no four distinct points lie on a circle. Write
\[
 h(n)=\min\{D(P): |P|=n,\ P\text{ in general position}\}.
\]
The family is nonempty for every $n$. Starting with the empty set, at
each step avoid the previous points, their pair lines and the circumcircles
of all triples. A line distinct from the finitely many forbidden lines
meets the forbidden set in only finitely many points. The possible counts
are integers between $0$ and $\binom n2$.

\begin{theorem}[Erd\H{o}s problem 98]\label{thm:main}
For every real $C>0$ there is an integer $N(C)$ such that
\[
  |P|=n\ge N(C),\quad P\text{ in general position}
       \quad\Longrightarrow\quad D(P)>Cn .
\]
Equivalently, $h(n)/n\to+\infty$.
\end{theorem}
A weak lower bound $D(P)\ge Cn$ for every fixed $C$ would give the same
statement by using $C+1$. The threshold is uniform over $P$ and may depend
on $C$. 

Erd\H{o}s asked the limit question in \cite[p.~101]{E75}.
The addendum to \cite[p.~54]{E83} specifies the largest universal
guarantee, and \cite[pp.~167--168, (2)]{E87} places the two problems
side by side. The numbering follows Bloom \cite{Bloom}.
\subsection{What the distance bound would force}
At most three other sites lie at any given distance from a site, so
$D(P)\ge(n-1)/3$. For $n\ge10^4$ McKenna \cite[Theorem~1]{McK} reports
$D(P)>(1/3+1/40)n$. With just the collinearity restriction, \'Agoston
and Bhowmick \cite{AB} obtain $\lfloor n/3\rfloor+1$ for $n\ge4$.
Erd\H{o}s, F\"uredi, Pach and Ruzsa \cite[Theorem~3.1]{EFPR} construct
sets in general position with $h(n)\le n\exp(O(\sqrt{\log n}))$,
ruling out a lower bound of order $n^{1+\varepsilon}$ for any fixed
$\varepsilon>0$.

Suppose $D(P)\le Cn$ for arbitrarily large $n$, with $C\ge1$ fixed.
The two geometric exclusions enter differently. Each point has at most
three partners at a prescribed positive distance. Also, two distinct
locations can lie together on circles centered at at most two points
of $P$, since all such centers lie on one perpendicular bisector.

\para{Normalizing a positive fraction}
By counting circle incidences we first control the number of rigid
motions that take many points back into $P$. We use these estimates
to rule out two ways that a rescaled population can concentrate.
A nonatomic component on a line would give a strip of minimal width
in which the short segments have too many exact matches. Concentration at a succession
of separated scales would force the distribution of the lengths
between two groups to spread faster than the available labels allow.

\para{Finding close pairs at shrinking scales}
Passing to a subsequence and keeping a fixed positive fraction gives a
bounded configuration whose limiting probability gives zero mass to
every line. A similarity preserves all distance equalities. Keeping
a fraction $\alpha$ changes $C$ to at most $C/\alpha$. In the rest of
the argument $n$ denotes the size of the retained set. We prove
\[
 \Pr(|X-Y|\le r)\ll r^{7/4},\qquad n^{-1/1000}\le r\le4,
\]
for independent uniform sites $X,Y$. Weak convergence alone does
not give this moving-scale estimate. We compare squared distances
from several points and use an expansion argument for projections.

\para{Counting the images of one more point}
At each of many widths $h$ we select $\gg hn^3$ well-separated
ordered triangles in thin strips with only $O(h^2n^3)$ possible
ordered triples of lengths. Disjoint selections over logarithmically many widths yield $\gg n^3\log n$ congruences. Appending one more
point yields $\gg n^4$ distinct records after controlling repetitions.
The same records can be counted using circles with nearby radii.
That count gives $o(n^4)$ and proves Theorem~\ref{thm:main}.

\medskip
\begin{center}
\begin{minipage}[c]{.40\linewidth}
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(170,82)(-10,-26)
\linethickness{.42pt}
\put(0,0){\line(1,0){150}}
\qbezier(0,0)(31,14)(62,28)
\qbezier(62,28)(106,14)(150,0)
\put(0,0){\circle*{4}}
\put(150,0){\circle*{4}}
\put(62,28){\circle*{4}}
\linethickness{.32pt}
\multiput(62,0)(0,4){7}{\line(0,1){2}}
\put(62,5){\line(1,0){5}}\put(67,0){\line(0,1){5}}
\put(62,39){\makebox(0,0){$z$}}
\put(-5,-7){\makebox(0,0){$x$}}
\put(155,-7){\makebox(0,0){$y$}}
\put(31,-9){\makebox(0,0){$p$}}
\put(106,-9){\makebox(0,0){$q$}}
\put(70,13){\makebox(0,0){$t$}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.56\linewidth}
\small
\textbf{Why the square of the width matters.}
Here the altitude $t$ divides the base into lengths $p,q>0$.
For $u=p,q$ the error in replacing the sloping side by $u$ is
\[
 \sqrt{u^2+t^2}-u=\frac{t^2}{\sqrt{u^2+t^2}+u}
 \le\frac{t^2}{2u}.
\]
If $p,q$ stay away from zero, the triangle inequality has slack
$O(t^2)$. Section~\ref{sec:7.3} uses this gain to count length triples.
\end{minipage}
\end{center}
\newpage
\subsection{Guide to the proof}
Sections~\ref{sec:2}--\ref{sec:7} give the proposed proof of
Theorem~\ref{thm:main}. Section~\ref{sec:formal} is a guide to a
separate formal proof. The final count in Section~\ref{sec:7}
can be read first, taking the
preceding close-pair estimate and Sections~\ref{sec:2.1}--\ref{sec:2.4}
as inputs. The two uses of a fourth point have different purposes.
The first controls typical triangle multiplicities. The second uses
that control on a triangle containing the additional point.

\begin{quote}\small
\navline{sec:2}{Motions and incidences}
\navline{sec:3}{Concentration on a line}
\navline{sec:4}{Concentration at separated scales}
\navline{sec:5}{Projections and four squared distances}
\navline{sec:6}{Close pairs at shrinking radii}
\navline{sec:7}{Nearly collinear triangles and the final count}
\navline{sec:applications}{Crescents and repeated multiplicities}
\navline{sec:formal}{Correspondence with the formal proof}
\end{quote}

The main outside inputs are the bounded-doubling consequence of
Sanders' theorem stated by Henriot \cite[Theorem 1]{Hen}, the conic
case of Pach and de Zeeuw \cite[Theorem 1.1]{PZ}, and the line incidence
theorems of Guth and Katz \cite[Theorems 2.10 and 2.11]{GK}.
The argument in Section~\ref{sec:5.1} uses the gap idea of Guth, Katz
and Zahl \cite[Sections 4--6]{GKZ}. We use standard facts about weak
convergence, disintegration, Lusin's theorem, Lebesgue differentiation,
the inverse function theorem and Fourier inversion.

\para{Conventions}
A site is a point of $P$. A pin is a site held fixed while the other
endpoint varies. We call a set satisfying both general-position
conditions \emph{strict}. A label refers to one distance value.
Lengths and squared lengths are interchangeable when counting equalities.
We specify the choice when estimating interval widths. A site has mass
$1/n$ unless otherwise stated. Sampling is independent with replacement
unless specified. All logarithms are natural. We use $\ll$ and $\lesssim$
for an upper bound up to a constant factor, and $\asymp$ for two such
bounds. Constants are independent of $n$ but can depend on $C$ and on
explicitly fixed choices along a subsequence. A positive fraction is
bounded below independently of $n$.

\subsection{Related results and the role of the hypotheses}

\para{Crescent configurations}
For problem 217, Wang \cite[Theorem 1.1]{W} proposes eventual
nonexistence. Her Theorem 1.2 gives an interval of multiplicities with a
linear excess of distance classes for some absolute positive coefficient.
Section~\ref{sec:applications} derives the same nonexistence conclusion
and an excess on $[1,n]$ for \emph{every} fixed positive coefficient.
Both arguments use incidence bounds and entropy estimates. Wang compares
heights of rotations after an algebraic realization. Our final
contradiction counts images of points in the real plane. For sets admitting
an ordering in which extending an index interval strictly increases its
endpoint distance, Yu \cite[Theorem 1]{Yu} gives an explicit linear
bound that already excludes crescents of size at least five. No such
ordering is assumed here.

\para{Unrestricted distances}
Price \cite[Theorem 1.1]{Price} proposes a lower bound of order
$n/\sqrt{\log n}$ without geometric restrictions. Building on Price,
Goel \cite[Corollary 5.7]{Goel} gives a covering by $O_A(\sqrt n)$
parallel lines when $D(P)\le A n/\sqrt{\log n}$ for fixed $A$ and
large $n$. With at most two sites per line, that covering would give
$n=O_A(\sqrt n)$. The covering would thus rule out that regime. The
hypothetical bound $D(P)\le Cn$ here allows a factor of order
$\sqrt{\log n}$ more distances. Amit \cite[Theorems 1.3 and 1.4]{Amit}
studies arithmetic rigidity at the smaller scale under explicit
hypotheses. None of these recent results is an input to our proof.

\para{Another restriction on triples}
The next question on the same page of Erd\H{o}s \cite[p.~101]{E75}
requires each triple to determine three lengths. It allows collinear
triples with unequal adjacent gaps, such as $0,1,3$ on a line.
Conversely an equilateral triangle is in general position under our
definition. Pham and Shen \cite[Corollaries 1.2 and 1.3]{PS} report a
fixed proportional improvement over the elementary bound of $n-1$
under the three-length hypothesis, together with an estimate comparing
the distance sets at two pins. Neither hypothesis implies the other.
We make no claim of priority.

\section{Isometries, triangle multiplicities and assignments}\label{sec:2}
\running{Motions and incidences}
Fixing the orientation and the images of two different sites determines
a rigid motion. A large family of such motions must send the set to
many different locations. The entropy estimate below quantifies this
observation. We then count equal-length comparisons subject to restrictions
on the allowed images of each endpoint.

Let $P$ be a strict set of $n\ge3$ sites in the real Euclidean plane. Write $\mathcal D$
for the set of distinct positive distances, and suppose $|\mathcal D|\le Cn$ for fixed
$C\ge1$. All constants may depend on $C$. Logarithms are natural, $L=\log(2n)$, $N=\log
n$. Each pin has at most three partners at any one distance. Each nonzero ordered
segment has at most $3n$ possible images with given length. Two distinct point
assignments of equal positive separation on both sides determine one isometry for each
sign of orientation.

\subsection{Circles}\label{sec:2.1}

For $m$ points and $\ell$ distinct circles of positive radii suppose at most
$\kappa\ge1$ circles pass through any two of the points. Let $J$ count intersecting
pairs of circles. The number of incidences satisfies
\begin{equation}\label{eq:2.1}
                 I\ll \kappa^{1/3}m^{2/3}J^{1/3}+\kappa m+\ell.
\end{equation}
Here and below a tangency counts as an intersection. Join the points cyclically on each
circle having at least three points, giving at least $I-2\ell$ arcs. The parallel
classes of the resulting multigraph, indexed by unordered endpoint pairs, have size at
most $\kappa$. In each class keep at most one arc, with probability $1/\kappa$ per arc,
independently between classes. The expected edge count is at least $(I-2\ell)/\kappa$.
Expected crossings are $O(J/\kappa^2)$. At a vertex no arc passes through the vertex
internally, so incident arcs can be separated in a small disk. At a nonvertex multiple
meeting use chords in a small disk in general position, introducing at most one crossing
per pair there. Different circles meet at most twice. Two arcs of the same parallel
class cannot survive together.

We recall the crossing lemma of Ajtai, Chv\'atal, Newborn and
Szemer\'edi \cite{ACNS} and, independently, Leighton \cite{Lei}.
A simple graph with $e$ edges and $m$ vertices has crossing number $\gg
(e-6m)_+^3/m^2$ for $m>0$. In a minimum drawing crossings between adjacent edges can be
eliminated by exchanging initial portions up to a crossing and smoothing, erasing any
loops left on an arc. This does not increase other crossings. Removing one edge per
crossing gives $e\le3m+\#\{\text{crossings}\}$. For $e\ge6m$ apply this to the induced
graph on an independent sample of vertices of rate $p=6m/e$, with the inherited drawing.
The terms have expectations $p^2e,3pm,p^4\#\{\text{crossings}\}$, proving the bound.
Jensen now gives \eqref{eq:2.1}.

In particular, for an arbitrary fixed family of circles with at most a constant $\kappa$
through any pair of distinct locations, the number of locations on at least $j$ circles
for $j\gg_\kappa1$ is
\begin{equation}\label{eq:2.2}
                              O_\kappa(J/j^3+\ell/j).
\end{equation}
For $j\ge2$ the candidate locations form a finite set. If the centers range over a set
$D$ with at most $B$ on any line, one may take $\kappa=B$ by perpendicular bisectors.
Take $|D|\le Bn$, radii in $\mathcal D$. If $gP$ meets $D$ at least $a$ times, every
location in $gP$ lies on at least $a-1$ of the circles. Hence for $a$ greater than a
constant depending only on $B$, the union of these images satisfies
\begin{equation}\label{eq:2.3}
                       \left|\bigcup_{g:\, |gP\cap D|\ge a}gP\right|\ll_B n^4/a^3+n^2/a\ll_B n(n/a)^3 .
\end{equation}
Constants here still allow $C$. For $D=P$ put $d(U)=\#\{y\in P:|U-y|\in\mathcal
D\cup\{0\}\}$. We have
\begin{equation}\label{eq:2.4}
 \#\{U:d(U)\ge j\}\ll n^4/j^3\quad (3\le j\le n),\qquad
                     \sum_{d(U)\ge3}d(U)^3\ll n^4 L .
\end{equation}
For large $j$ apply \eqref{eq:2.2} at $j-1$, since the zero radius adds at most one at
each location. The two terms are $O(n^4/j^3+n^2/j)$, with the first sufficient for $j\le
n$. For bounded $j\ge3$ every location counted lies on two positive-radius circles, so
the pair-intersection bound suffices. The second part of \eqref{eq:2.4} follows from its
first part by dyadic summation.

\subsection{Entropy and the size of a union of images}\label{sec:2.2}

Write $\mathsf H$ for Shannon entropy in nats. For $X$ uniform on $P$ and $G$
independently uniform on a nonempty set of at most $n^2$ direct isometries write
\[
                   s(G)=\mathsf H(GX)-N .
\]
We prove
\begin{equation}\label{eq:2.5}
                           \mathsf H(G)\le4 s(G)+O(1).
\end{equation}
We establish the estimate first for translations and then for all direct isometries. For
either group and fixed $P$ let $F$ be the supremum of the left side minus $4s(G)$ over
the allowed $G$. It is between zero and $2N$ since $s\ge0$ by conditioning on $G$.
Choose a $G$ within one of the supremum.

Take independent uniform $X,Y$ independent of $G$, put $U=GX,V=GY,\ s=s(G)$. The common
marginal gives its atoms masses in $[n^{-3},n^{-1}]$ and gives every line mass at most
$2/n$. Group $u$ by the nonnegative integer $i=\lfloor-\log\Pr(U=u)-N\rfloor$. With
$m_i=n e^{i+1}$ the group has size at most $m_i$ and line cap $2m_i/n$. The index has
expectation at most $s$ and entropy $O(\log(2+s))$, by comparison with a geometric law
of mean $1+s$. Use the same grouping on $V$. For indices $i,j$ the conditional joint
support is bounded using \eqref{eq:2.1} on the first group and circles centered in the
second of radii in $\mathcal D$, plus diagonal pairs. As $\kappa\le2m_j/n$, the bound is
\[
   O\big((m_j/n)^{1/3}(m_i n m_j)^{2/3}+ m_i m_j/n + n m_j\big)
                           \ll n^2 e^{2i/3+j}.
\]
Indeed $i\le2N$ suffices for the middle term. Taking logs and averaging gives
\[
                  \mathsf H(U,V)-2N\le(5/3)s+O(\log(2+s)).
\]
Given $U=u$ the posterior $G_u$ is uniform on the subfamily with $u\in gP$, since the
conditional probability of $u$ at each compatible $g$ is $1/n$. $Y$ stays independent
and uniform. Therefore
\[
 \mathbb E\mathsf H(G_U)=\mathsf H(G)-s,\qquad
 \mathbb E s(G_U)=\mathsf H(V\mid U)-N\le (2/3)s+O(\log(2+s)).
\]
Since $\mathbb E[\mathsf H(G_U)-4s(G_U)]\le F$, near-maximality gives
$F\ge\mathsf H(G)-s-4((2/3)s+O(\log(2+s)))$ and
$F\le\mathsf H(G)-4s+1$. Hence $s/3\le1+O(\log(2+s))$ and $s=O(1)$.

Keep the atoms of $U$ of mass at least $1/(Kn)$, for $K$ fixed large enough that they
carry at least 0.99 of the mass by Markov on the excess self-information. This set $D$
has at most $Kn$ sites, $2K$ on any line and $3K$ on any circle, using strictness of
each image. Let $A$ be the motions in $G$ with at least $0.9n$ hits in $D$. Then
$T=|A|\ge 0.9|\operatorname{supp}G|$, and $T\asymp e^F$.

Some fixed $\delta>0$ gives at least $\delta T^2$ ordered pairs $g,h\in A$ with $|gP\cap
hP|\ge\delta n$, by Cauchy--Schwarz on $D$. Thus $g^{-1}h$ belongs to the set $R$ of
motions in the current group with $\delta n$ hits from $P$ to $P$. For large $n$ this
set has size at most $n^2$, by at most $3n^3$ ordered equal-segment comparisons divided
by $\delta n(\delta n-1)$. For the uniform law on $R$, \eqref{eq:2.3} bounds the entropy
increase by $O(1)$. Hence $|R|\ll e^F\ll T$.

\subsection{Bounding the entropy deficit in two groups}\label{sec:2.3}

First we extract a set with small difference set by dependent
random choice, in the spirit of the Balog--Szemer\'edi--Gowers
argument (see Fox and Sudakov \cite{FS} for the method).
Join two copies of $A^{-1}$ by $x\sim y$ when $xy^{-1}\in R$. Two left vertices are bad
partners if they have fewer than $\delta^2 T/64$ common neighbors. For $W$ the
neighborhood of a uniformly random right vertex,
$\mathbb E|W|^2\ge\delta^2 T^2$ and the expected number of ordered bad pairs in $W$ is
at most $\delta^2 T^2/64$. Fix $W$ with $|W|^2-32\#\mathrm{bad}\ge\delta^2T^2/2$. Remove
vertices with more than $|W|/4$ bad partners to leave $B\subset A^{-1}$ of size $b\gg
T$. Any $x,y\in B$ have $\gg T$ common good partners $z$ in $W$. Choosing common
neighbors $p$ for $x,z$ and $q$ for $z,y$ yields $\gg T^3$ distinct tuples
\[
                    (xp^{-1},zp^{-1},zq^{-1},yq^{-1})\in R^4
\]
per fixed pair, where the four coordinates range in $R$ independently for the upper
bound. The alternating product gives $xy^{-1}$, so
\begin{equation}\label{eq:2.6}
                             |BB^{-1}|=K_1 b,\qquad K_1\ll1.
\end{equation}

For translations put $Z$ equal to the shifts of $B^{-1}$, so $|Z-Z|=O(b)$. Each shift
maps at least $0.9n$ sites into $D$. Some $d\in D$ therefore has $\gg b$ representations
$x+z$ with $x\in P,z\in Z$, by averaging. The participating shifts $Z_0$ lie in $d-P$,
so contain no nonconstant three-term arithmetic progression. They have $|Z_0-Z_0|\ll
|Z_0|$, implying $|Z_0+Z_0|\ll |Z_0|$. For the last implication, use the argument of Petridis
\cite[Proposition 2.1]{Pet}. Choose nonempty $W\subset Z_0$ minimizing
$k=|W-Z_0|/|W|$. For any finite set $V$, adding translates one at a time proves
$|W+V-Z_0|\le k|W+V|$. For the overlap $W'+v$ of the next translate with those already
added, at least $k|W'|$ points of $(W+v)-Z_0$ were already covered. Apply this with
$V=-Z_0$ and note that the set on the left contains a translate of $-Z_0-Z_0$.

A progression-free set of this bounded doubling in the real plane has bounded size. To
reduce to the integer form of Sanders' theorem as stated by Henriot \cite[Theorem
1]{Hen}, take coordinates in a rational basis for the finite-dimensional rational span
of the point coordinates, clear denominators, and take an integral linear functional
injective on the finite set of sums and the set itself. Finitely many proper hyperplanes
can be avoided by testing $(1,t,\ldots,t^{r-1})$ for sufficiently large integer $t$.
This preserves cardinalities and reflects progressions. The allowed doubling in that
theorem tends to infinity, a contradiction for unbounded $b$. Thus $F=O(1)$ in the
translation case.

Consequently for any fixed target $D$ with $|D|\le B_0 n$, line cap $B_0$, the number of
translations with at least $a$ hits is $O_{B_0}((n/a)^{12})$ for $1\le a\le n$. This
follows for large $a$ from \eqref{eq:2.3}, \eqref{eq:2.5}, and the elementary count $B_0
n^2/a$ ensuring eligibility. For bounded $a$ that elementary count suffices. This also
applies to any rotated copy of $P$.

For the full direct group resume at \eqref{eq:2.6}. Each class of $A$ with a common
rotation has bounded size by the translation result with the fixed line cap in $D$. For
any fixed locations $x,y$ the class satisfying $gx=y$ also has bounded size. Each site
other than $x$ has at most $3K$ possible targets in $D$ by the circle about $y$, and the
two images determine $g$. Divide by $0.9n-1$. Both class bounds hold on $B$ by inversion.

In $B^{-1}B$ take the symmetric subset $E$ of elements with at least $b/(2K_1)$
representations. The sum of squared multiplicities equals that for $BB^{-1}$, by
rearranging the equality of two products, so it is at least $b^3/K_1$. Small
multiplicities use at most half of this lower bound. Thus $|E|\gg b$, since all
multiplicities are at most $b$. For each product of four elements of $E$ fix one
factorization and represent each factor as $v_i^{-1}w_i$ from $B$. The five entries
\[
             (v_1,w_1v_2^{-1},w_2v_3^{-1},w_3v_4^{-1},w_4)
\]
recover the product, hence its chosen factorization, then each $v_i,w_i$ in order. There
are at most $b^2(K_1 b)^3$ tuples, so $|E^4|\ll b$. Each rotation class or fixed-image
class in $E$ has bounded size by fixing $v$ first in $v^{-1}w$ and using the class bound
on $B$, then dividing by the minimum number of representations. For large $b$ there is a
nontranslation $g\in E$ with fixed point $x$. Its conjugates by $E$ have that same
rotation and $\gg b$ distinct fixed points, the images of $x$. Multiplying on the right
by one representative in $E$ per rotation gives $\gg b^2$ distinct elements of $E^4$,
impossible. This bounds $b$, hence $F$, proving \eqref{eq:2.5} throughout. All small-$n$
exceptions for fixed constants are absorbed by $F\le2N$.

\subsection{Rich motions and repeated triangles}\label{sec:2.4}

Let $k(g)=|P\cap gP|$ for either orientation. For $2\le a\le n$,
\begin{equation}\label{eq:2.7}
                            \#\{g:k(g)\ge a\}\ll (n/a)^{12}.
\end{equation}
For a fixed sign, the elementary bound $3n^3/[a(a-1)]$ comes from ordered comparisons.
When this exceeds $n^2$, it is itself $O((n/a)^4)$ since then $n\ll(n/a)^2$. Otherwise
apply \eqref{eq:2.5} to that family and use \eqref{eq:2.3}, absorbing bounded $a$ with
the elementary bound. For reversing maps reflect $P$ on the input side.

For an ordered triple $t$ of distinct sites of $P$ let $m(t)$ be the number with the
same ordered three lengths, including itself and either orientation. Then
\begin{equation}\label{eq:2.8}
                               \sum_t m(t)^{1/4}\ll n^3 L .
\end{equation}
There are $m(t)$ isometries $g$ with $t\subset gP$ by strictness. Select the more frequent orientation. It has at most $3n\le n^2$ members since an ordered preimage edge determines $g$
of fixed sign. By \eqref{eq:2.5} its images have union of size $\gg n\,m(t)^{1/4}$. Each
location sees the three sites of $t$ at allowed distances including zero. Sum over $t$
and use \eqref{eq:2.4}. In particular, at most $O(n^3/L)$ triangles have $m(t)>L^8$.

\subsection{Encoding assignments by lines}\label{sec:2.5}

We need two incidence theorems. By Pach and de Zeeuw \cite[Theorem 1.1]{PZ}, any proper
conic in the real plane contains $O(n^{3/4})$ sites of $P$. In detail, a polynomial of
degree at most two which is not identically zero either defines a curve without a line
or circle, giving $\gg t^{4/3}$ distinct distances on $t$ sites with absolute constants,
or the line and circle caps suffice (a union of two lines gives at most four). Empty and
singleton zero sets are immediate. The same upper bound holds after reflection. By Guth
and Katz \cite[Theorems 2.10 and 2.11]{GK}, for $D^2$ lines in real affine three-space
with at most $D$ coplanar and $O(D)$ on any regulus, there are $O(D^3/j^2)$ intersection
points of richness at least $j$ for $2\le j\le D$.

We use the Elekes--Sharir approach \cite{ES}, in a form of the line
coordinates used by Guth and Katz \cite[Section 2]{GK}.
Represent the assignment $p\mapsto q$ by the projective line completing
\begin{equation}\label{eq:2.9}
                 2R=p+q+t\,J(p-q),\qquad (R,t)\in\mathbb R^3,
\end{equation}
where $J$ is counterclockwise rotation by $\pi/2$. Take $p$ in $P$, $q$ in $P$ for
direct motions, or $q$ in a fixed reflected $P$ for reversing motions, undoing the
reflection on output. The constant and slope recover $p$ and $q$. At finite $(R,t)$, the
relation $q-R=-(I-tJ)^{-1}(I+tJ)(p-R)$ determines a common direct motion. At infinity
the last direction coordinate is nonzero and the common slope determines a translation.
Two distinct lines meet exactly when their assignments preserve positive separation. For
the forward implication use the common motion. Conversely take differences in
\eqref{eq:2.9} between the assignments. Writing $a=p-p'$, $b=q-q'$, the vector $a+b$ is
perpendicular to $a-b$ for equal lengths. If $a=b$ the lines are parallel, otherwise one
real $t$ solves the difference equation.

A family of pairwise intersecting lines has all pair distances equal between domain and
range, so it extends to a single isometry of some sign, by equality of Gram matrices
after subtracting the first point. Delete every assignment of every isometry with at
least $n^{99/100}$ hits, allowing both signs. By \eqref{eq:2.7} this costs $O(n^{1.12})$
lines and $O(n^{2.12})$ ordered pairs of intersecting lines, since any one line meets at
most $3n$ others. All concurrent or coplanar families now have size at most
$n^{99/100}$.

For reguli we give the argument in projective coordinates. The exterior product of two
vectors spanning the line, using its point at $t=0$ and its direction in homogeneous
coordinates, has six entries that are an invertible linear transformation of
\begin{equation}\label{eq:2.10}
                          (1,p_1,p_2,q_1,q_2,|p|^2-|q|^2).
\end{equation}
Indeed the four linear entries include both the constant and the slope, and their planar
determinant is $(|p|^2-|q|^2)/4$. In one ruling of a smooth doubly ruled quadric these
vectors span a space of dimension at most three. Each has zero exterior product with
each of three fixed opposite-ruling vectors. These three are independent since two skew
lines have nonzero exterior pairing, so any linear combination of their vectors using
both terms has nonzero exterior square and cannot be a line vector. The pairing on the
six-dimensional space of two-vectors in four dimensions is nondegenerate, as seen on the
coordinate basis. Equivalently the ruling in the standard quadric of rank-one two-by-two
matrices is obtained from a fixed row or column factor, with coordinates quadratic in
that factor. The bound applies to both rulings.

Thus the tuples after the leading 1 in \eqref{eq:2.10} lie in an affine space of
dimension at most two. If each site projection has dimension at most one there are at
most four assignments. Otherwise interchange the projections if needed. With a
two-dimensional $p$ projection,
\[
                       q=A p+b,\qquad |p|^2-|q|^2=\ell(p)
\]
for affine $\ell$. If $A$ is orthogonal the lines intersect pairwise so at most one is
in the ruling. Otherwise substitution yields a nonzero polynomial of degree two on $p$,
giving $O(n^{3/4})$ choices of $p$ and one $q$ each by the conic bound. Thus every
regulus has $O(n^{3/4})$ lines. This estimate also holds before deletion.

Here are the forms of the line incidence theorem we need. First apply a generic
projective change of chart to make all pair intersections affine. For $M\ge n^{1.98}$ any selection of at most $M$ surviving lines has
\begin{equation}\label{eq:2.11}
       O(M^{3/2}/j^2)\quad\text{points of richness at least }j\ge2.
\end{equation}
Pad to $D^2$ for $D=\lceil\sqrt M\rceil$ by generic lines skew to all earlier lines and
avoiding every quadric through three earlier mutually skew lines. The latter quadric is
unique up to scalar. Take the first two lines as complementary vector planes in
four-space, the third as the graph of the identity. A quadric through these must be
bilinear in the two planes and alternating upon identifying them, giving uniqueness.
Each requirement avoids a proper algebraic subset in line parameters. A smooth doubly
ruled quadric containing any of the added lines has at most four lines earlier than the
last one added. Indeed five earlier lines on it would include three in the same ruling.
Those three are mutually skew and would have excluded the last line. This observation
concerns only the smooth quadrics needed in the regulus hypothesis. The plane and point
caps remain valid. This proves \eqref{eq:2.11} by the stated line theorem and the
concurrency cap. Projective charts do not increase the quadric cap since the projective
closure of a regulus is of this type.

In applying these estimates, richness means the number of lines through
a point, equivalently the number of assignments at the corresponding
motion. Here and in the following two bounds take $K\ge1$.
In a single list the ordered comparisons at actual richness at most $K$ cost
$O(M^{3/2}\log(2K))$ by dyadic summation. More generally the same bound holds if each
point is charged $O(\min(j^2,Kj))$ for its actual $j$. Two disjoint lists with
allowances $n^{1.98}\le M_1\le M_2$ then have
\begin{equation}\label{eq:2.12}
                   O(M_2\sqrt{M_1}\log(2K))
\end{equation}
cross comparisons at motions where the lesser of the two hit counts is at most $K$.
Batch the second list into $O(M_2/M_1)$ lists of size at most $M_1$ and use the first
list each time. The minimum condition persists on taking a sublist.

For a partition of assignment lines into bins, each of size at most $\theta n^2$,
$n^{-0.02}\le\theta\le1$, the number of ordered comparisons with lines in the same bin
and with at most $K$ assignments from that bin at the motion is
\begin{equation}\label{eq:2.13}
               O(n^3\sqrt\theta\log(2K)+n^{2.12}).
\end{equation}
To avoid a charge per small bin, group whole bins greedily to form $O(1/\theta)$ lists
of size at most $2\theta n^2$. At each intersection the comparisons contributed by
low-richness bins are at most $\min(j^2,Kj)$ using the list richness $j$, even if other
bins are rich. This proves \eqref{eq:2.13}, including the one deletion. One can take
$K=n$ for the unrestricted estimate. These bounds count each pair via its unique motion
in the chosen orientation. They also apply when the assignments were selected from a
larger population under the same hypotheses.

\section{Excluding a continuous component on a line}\label{sec:3}
\running{Concentration on a line}

Throughout the spatial argument $P$ runs over any growing sequence of real strict sets
with $D(P)\le Cn$ for fixed $C$. A subpopulation of size at least a fixed positive
fraction satisfies these conditions in its own size with a changed constant. We can pass
to subsequences and apply similarities. Weak limits use empirical probabilities, unless
a subpopulation is explicitly given the original weights $1/n$.

\subsection{Reduction to a line}\label{sec:3.1}

\textbf{Claim.} If the sets are bounded and converge in empirical law to
$\mu$, its nonatomic part gives every line zero mass.

The argument from a hypothetical line component to a contradiction
has three stages. First, the pin bound makes the component absolutely
continuous along the line. Next, on rescaling only the transverse
coordinate, short matches produce a graph carrying positive mass.
Reflections force part of that graph to be affine. A final use of
reflections between this part and a separated set of sites contradicts
the choice of strip width. The line argument and the analysis of
separated scales in Section~\ref{sec:4} build on ideas of \cite{Pinned}.

We use the following selection rule throughout. Given a submeasure of a weak limit in a
compact metric space, one may retain a sublist of sites whose empirical submeasure
converges to that submeasure. At fixed accuracy partition into finitely many sets of
small diameter and null boundary for the limit, using balls at continuity radii. Retain
the requested asymptotic counts up to rounding and $o(n)$ deficits in each part, then
let accuracy increase sufficiently slowly. For a submeasure carried by a closed set one
can keep all retained sites uniformly at distance tending to zero from it, retaining
only from parts of positive requested mass.

Suppose the claim fails. Thin to a positive population converging to a nonatomic
probability $\sigma$ on one horizontal line, with the sites uniformly approaching it.
Renumber by its size $n$. The finite measures placing mass $1/n$ on each physical
distance including zero have a weak subsequential limit on a compact interval. Every pin
distance law from a point of $\operatorname{supp}\sigma$ to $\sigma$ is dominated by
three times this limit. Indeed take pins tending to that point and apply the pin degree
bound to each nonnegative continuous test. Lifting each radius to both signs, the
translates $T_{-x}\sigma$ of the horizontal law, $x\in\operatorname{supp}\sigma$, are
dominated by a single finite measure $\Lambda$.

\subsection{Translation continuity}\label{sec:3.2}

We show that this domination implies $\sigma\ll dx$. Use the translation-invariant
metric
\[
             d(s,t)=|s-t|+\|T_s\sigma-T_t\sigma\|_{\mathrm{TV}}
\]
on the real line, where the norm is total variation. There is a compact $K$ of positive
$\sigma$-mass in its support on which $x\mapsto T_{-x}\sigma$ is continuous in total
variation. The map is Borel into the separable space $L^1(\Lambda)$ of densities, since
distance to any fixed member is Borel by testing the variation norm against a countable
dense family of continuous functions on a compact interval. Apply Lusin's theorem.
Translation invariance of the metric now shows $K-K$ is $d$-compact. It contains a
$d$-ball about zero. Indeed $d(t,0)\to0$ implies $T_t(\sigma|K)\to\sigma|K$ in variation
by approximating the indicator in $L^1(\sigma)$ by a continuous compactly supported
function and using its uniform continuity. Hence $K+t$ and $K$ intersect for all
sufficiently small $d$-distances.

Here is a direct argument that $d$-convergence to zero agrees with ordinary convergence
there. Choose $a>0$ so that $\{d(t,0)\le2a\}\subset K-K$. The shell $a\le d(t,0)\le2a$
is $d$-compact, so it avoids an ordinary interval $(-b,b)$ about zero for some $b>0$,
even if the shell is empty. There is a sequence $t_l>0$ with $d(t_l,0)\to0$ since $K$ is
infinite and $d$-compact and $d$ is translation invariant. If $d(t_l,0)<a$, all
nonnegative integer multiples $m t_l<b$ satisfy $d(m t_l,0)<a$. A first exit would lie
in the forbidden shell by the triangle inequality. The same applies to negatives. Every
ordinary point of $(-b,b)$ is a limit of such multiples, so lies in the $d$-compact
closed ball of radius $a$ since its image in the ordinary line is closed. On that
compact ball the identity into the ordinary line is a homeomorphism onto its image. This
proves continuity at zero. Convolution with probabilities of smooth densities supported
in shrinking intervals therefore approximates $\sigma$ in total variation, proving
absolute continuity.

Thin once more to a submeasure of positive mass with bounded density, renormalizing. We
now have a bounded horizontal density for the limiting population. All sites approach
the horizontal line uniformly. Take a narrowest closed strip containing at least
$\lceil4n/5\rceil$ sites, of half-width $w$. It exists by compactness of the normal
directions and finiteness of subsets, $w>0$ for large $n$ by strictness, and $w\to0$.
Its central lines converge to the horizontal line since any other subsequential limit
would carry positive mass at the intersection of two different lines. Rotate and
translate by a motion tending to the identity to make this center line the $x$-axis.
Write $u=y/w$. All sites have $\max|y|=o(1)$. Let $A$ be the sites with $|u|\le1$ and
pass to a weak limit of their $(x,u)$ marks with weights $1/n$, called $\sigma_0$. Its
horizontal marginal has a bounded density.

\subsection{Matching short segments}\label{sec:3.3}

A match is an ordered pair of directed positive segments $pq,p'q'$ of equal length. For
each of the two orientation signs choose the unique isometry taking $p$ to $p'$, $q$ to
$q'$. Call these two assignments its agreements. The following observation applies on
any selected list of agreements, including unions of specified roles. With $k$ the
number of agreements at the motion, for each fixed $T$ the count of matches with both horizontal gaps positive and $k\le T$ is $o_T(n^3)$. Indeed
\[
                         x_{p'}-x_p=x_{q'}-x_q+o(1)
\]
uniformly, since horizontal gaps differ from physical lengths by $o(1)$. Bin by
horizontal displacement with two half-mesh shifts at fixed small mesh $d$. A bin
contains $O(d n^2)$ assignments for large $n$, by the limiting horizontal density,
uniformly over the finitely many bins. Use \eqref{eq:2.13} with $K=T$ and send $d$ to
zero. The full pre-deletion counts $k$ are allowed because the estimate includes the
cost of deletion. For either sign $\sum k(k-1)\le3n^3$ over motions with two or more
agreements. Thus $\sum_{k>T} k=O(n^3/T)$.

Let $J_n(q)$ count matches entirely in $A$ of length at most $q$, without signs on the
gaps. For all sufficiently small fixed $q>0$,
\begin{equation}\label{eq:3.1}
                c q\le\liminf_n J_n(q)/n^3
                   \le\limsup_n J_n(q)/n^3\le C_1 q
\end{equation}
for fixed positive constants. The upper bound uses at most $3n$ ordered targets per
source segment and bounded horizontal density. For the lower bound take two horizontally
separated positive portions of $A$ and match edges across them with the same ordering.
There are $\gtrsim n^3$ matches by Cauchy--Schwarz. For one fixed sign count all
$A$-to-$A$ agreements at each motion. After excluding $k\le T$ the sum of $k^2$ over the
remaining contributing motions is $\gtrsim n^3$, uniformly in the fixed $T$ as $n$ goes
to infinity. Within each motion group the source abscissae into $O(1/q)$ intervals of
length at most $q/2$. There are at least $c' q k^2-k$ pairs of distinct agreements
internal to the intervals by Cauchy--Schwarz. Their physical lengths are at most $q$ for
large $n$, and they count disjointly across motions of that sign. Take $T>2/(c'q)$ to
give \eqref{eq:3.1}.

Pass to a subsequence on which the measures of matches in $A$ with weight $1/n^3$
converge weakly on the compact space of four marks. Let $J_n^\eta(q)$ impose also a
difference at least $\eta>0$ between the two source $u$ coordinates. We have
\begin{equation}\label{eq:3.2}
                 \lim_{q\downarrow0}\limsup_n
                                 J_n^\eta(q)/(qn^3)=0 .
\end{equation}
Consider a band $D<\mathrm{length}\le2D$ at fixed $D$. Reorient each segment separately
to make both horizontal gaps positive, losing at most a factor four. For large $n$ both
gaps are nonzero. If their angles are $\alpha,\alpha'$, then
\[
       |\sin\alpha|\ge\eta w/(2D),\qquad
       |\sin\alpha|,|\sin\alpha'|\le 2w/D .
\]
The direct motion and the reversing one have lower-left matrix entries
$\sin(\alpha'-\alpha)$ and $\sin(\alpha'+\alpha)$. Their difference has magnitude
$2|\cos\alpha'\sin\alpha|$. Hence for at least one sign the entry $s$ satisfies
\begin{equation}\label{eq:3.3}
                         c_\eta/D\le |s|/w\le C_2/D .
\end{equation}
Suppose instead that the limiting mass is at least $c_3 D$, for some fixed $c_3>0$ and
arbitrarily small fixed $D$. Here the band count includes the restriction on the two source
$u$ coordinates. The simultaneous limits exist when $\eta$ is a
continuity point for the limiting absolute increment distribution. Length converges uniformly to horizontal
distance and the limiting length distribution has bounded density by the ordered source
bound and the horizontal density. We can choose any finite number of these bands with
disjoint ranges \eqref{eq:3.3}. For each band and both possible signs together the sum
of $k^2$ on contributing motions with $k>T$ is $\gtrsim c_3 D n^3$ for large $n$ by the
small-richness estimate. Here $k$ counts all $A$-to-$A$ agreements.

At such a motion, subtracting two vertical equations gives source horizontal span at
most $4w/|s|\ll_\eta D$. For a fixed $q_0<\min D$ across the family, group these sources
into $O_\eta(D/q_0)$ intervals of size at most $q_0/2$. Taking $T$ sufficiently large
for the fixed family, each band therefore supplies $\gtrsim_\eta c_3 q_0 n^3$ matches of
length at most $q_0$, as in \eqref{eq:3.1}. In all bands together any match is used at
most twice, once for each sign, since \eqref{eq:3.3} is disjoint across bands. This
contradicts \eqref{eq:3.1} for a sufficiently large family. Thus the limiting band mass
is $o_\eta(D)$ as $D\downarrow0$. Sum dyadically toward zero using \eqref{eq:3.1} for a
remaining tail. This proves \eqref{eq:3.2} at continuity points, and then at all
positive $\eta$ by comparison with smaller continuity points.

\subsection{A graph and the action of reversing motions}\label{sec:3.4}

Combining \eqref{eq:3.1} and \eqref{eq:3.2}, for each $\eta>0$ and all sufficiently
small fixed $q$,
\[
       (\sigma_0\otimes\sigma_0)\{|x-x'|\le q,\ |u-u'|\le\eta\}\gtrsim q
\]
with constant independent of $\eta$. Use at most $3n$ target pairs per source pair and
weak convergence on this closed set. Write $\sigma_0(dx,du)=f(x)\,dx\,\kappa_x(du)$ by
disintegration, with $f$ bounded. Partition the $u$ range into intervals of width
$\eta$, assigning endpoints consistently. The bound applies also when replacing the
vertical test by membership in the same or at most two neighboring intervals in either
direction. Divide by $2q$, send $q$ to zero and use differentiation of the horizontal
densities $f(x)\kappa_x(I)$ and dominated convergence for the fixed finite mesh. By
$2ab\le a^2+b^2$ on neighboring terms,
\[
                      \int f(x)^2\sum_I \kappa_x(I)^2\,dx\gtrsim1 .
\]
Through nested meshes the squared sum decreases to the probability that two independent
conditional marks agree. Thus the conditional laws have atoms on positive mass. The
quantiles at rational levels between zero and one are measurable and together include
every atom. Some measurable graph therefore has positive $\sigma_0$-mass. Restrict to a
compact domain $E$ of positive length on which its function $F$ is continuous, with the
retained horizontal density bounded above and bounded below by a positive constant
almost everywhere on $E$. This follows by taking a positive-density superlevel
restriction of the graph measure and applying Lusin and inner regularity. Thin to this
part of the graph, giving a population $V$ approaching its closed trace uniformly in the
mark space.

We claim that for a positive Lebesgue measure set of shifts $h$ there exist bounded real
$s,v$ such that
\begin{equation}\label{eq:3.4}
              F(x+h)+F(x)=sx+v,\qquad x,x+h\in E
\end{equation}
on a positive-length set of $x$. This holds for any such positive compact graph trace.
Take two horizontally separated positive portions of $V$ and count matches of edges
between them in the same ordering. For the reversing sign keep motions contributing at
least one such match. Use $k$ for their total number of $V$-to-$V$ agreements. The selecting matches give $\sum k^2\gtrsim n^3$
by Cauchy--Schwarz. As $k\ge2$, the upper bound follows from
$k^2\le2k(k-1)$ and the ordered segment count. Write the physical motion as
\[
             (x,y)\longmapsto (a x+b y+h,\ b x-a y+w v),\quad a^2+b^2=1 .
\]
The selecting match of two positive gaps bounded below has bounded scaled ordinates.
Subtract the equations at its endpoints to get $b=O(w)$, $a=1+O(w^2)$, then $h,v=O(1)$.
Thus for $s=b/w$ the action on the marks differs uniformly by $o(1)$ from
$(x+h,-u+sx+v)$.

Let $\rho$ be the empirical probability of the $k$ source abscissae for a motion. Give
$(h,s,v,\rho)$ mass $k^2/n^3$, and take a subsequential nonzero finite weak limit
$\Theta$ on the compact parameter and probability space. We verify three facts.

\begin{enumerate}
\item The $h$ marginal has bounded density. Use $k^2\le2k(k-1)$. For each agreement the second
agreement in a match has at most $3n$ choices in total by the pin cap and uniqueness at
the given sign. Horizontal displacement differs uniformly from $h$ by $o(1)$, and the
limiting displacement law of independent sites has bounded density.
\item The mixture $\int \rho\otimes\rho\,d\Theta$ has bounded density. Distinct agreements use
at most $3n$ targets per ordered source pair. Diagonal terms at $k>T$ have total weight
$O(1/T)$ by Section~\ref{sec:3.3}. For $k\le T$ the number of selected motions is
$o_T(n^3)$ by the same section applied to selecting matches. This removes the diagonal
contribution in the limit. The mixture is indeed the limit of the finite mixtures since
taking products of probabilities is weakly continuous on the compact interval.
Consequently for $\Theta$-almost every parameter, $\rho$ has an $L^2$ density. For
dyadic intervals of length $d$, the integral of $\sum_I\rho(I)^2/d$ is uniformly bounded
by the joint density estimate. These sums increase under subdivision, so are bounded for
almost every parameter. The step densities then have an $L^2$-weakly convergent
subsequence and converge as measures to $\rho$.
\item For $\Theta$-almost every parameter, $\rho$ is carried by the $x$ set in \eqref{eq:3.4}.
Adjoin a sample of $\rho$ to the parameter. The limiting action and uniform convergence
in distance to the closed trace force all accumulation points to satisfy \eqref{eq:3.4}.
\end{enumerate}

These facts prove the claim, since almost every probability in the mixture is absolutely
continuous, and the set of $h$ supporting a positive-length fiber is measurable by the
compact-set construction in Section~\ref{sec:3.5}.

\subsection{From the graph relation to an affine trace}\label{sec:3.5}

Choose Borel functions $s(h),v(h)$ with \eqref{eq:3.4} on a set of $(x,h)$ of positive
area. In detail, \eqref{eq:3.4} defines a compact subset of the bounded parameter box
times $E$. The lengths of the $x$ fibers are upper semicontinuous by enclosing each
compact fiber in an open set of nearly its length. Thus the parameter sets with length
at least $1/m$ are compact and one projects to a set of positive $h$ length. On that
projection choose nested first closed dyadic subboxes in the $s,v$ plane meeting the
fiber, using compact projections to see that the choices are Borel. Their limit gives
the required functions. Extend $F$ boundedly and measurably to the line, keeping the
domain condition in \eqref{eq:3.4}.

Take a square $I\times H'$ of side $l$ with success density above $1-10^{-5}$, using the
Lebesgue density theorem. Except on at most $10^{-3}l$ length of $h$, the failure length
in $I$ is at most $0.01l$. For each $|d|<l/4$ choose $h$ such that $h$ and $h+d$ are both
good in $H'$. Subtract \eqref{eq:3.4} at $(x,h+d)$ from that at $(x+d,h)$, cancelling
the common value at $x+h+d$. On the middle half $J$ of $I$ except for length at most
$0.02l$ we obtain
\begin{equation}\label{eq:3.5}
                   F(x+d)-F(x)=U_d x+V_d,\qquad x,x+d\in E .
\end{equation}
These affine coefficients are unique by overlap on positive length and bounded uniformly
in $d$ by boundedness of $F$ and the span of the good set.

For $|d|,|e|,|d+e|<l/16$, compare \eqref{eq:3.5} for $d$, for $e$ based at $x+d$, and
for $d+e$. The good sets intersect in positive length, since the exceptions total at
most $0.06l$ and the shift is at most $l/16$. Equality of affine functions gives
\[
                  U_{d+e}=U_d+U_e,\qquad V_{d+e}=V_d+V_e+dU_e .
\]
A bounded locally additive function on a neighborhood of zero is linear there, by
continuity at zero from repeated doubling and rational approximation. Therefore
$U_d=\alpha d$ and $V_d-\alpha d^2/2=\beta d$. The function $F(x)-\alpha x^2/2-\beta x$
agrees at $x$ and $x+d$ on the good sets of \eqref{eq:3.5}. After substitution of the
coefficients this equality is a measurable condition. Integrate in $d$ to find a
positive area of pairs in $E^2$ of equal value. By Fubini a single value occurs on a
positive-length subset of $E$, hence on positive site mass by the lower density chosen
in Section~\ref{sec:3.4}.

If $\alpha\ne0$, restrict to this quadratic trace, using a compact positive portion, and
apply the claim \eqref{eq:3.4} again. The sum of the same quadratic at $x$ and $x+h$ has
nonzero quadratic coefficient for every $h$ and cannot agree with an affine function on
positive length. Thus there is a positive affine trace $u=\beta x+c$.

\subsection{Contradicting the minimal width}\label{sec:3.6}

Rotate by the angle of the line $y=w(\beta x+c)$ and translate it to the horizontal
axis, retaining the original $w$ as the scale. There is a positive subpopulation $V$
with $|y|=o(w)$ uniformly by thinning to the trace. On the entire population used to
choose $w$ we still have $|y|=o(1)$ uniformly and bounded limiting horizontal density.
By minimality of $w$ at least a fixed fraction have $|y|>w/2$ in the new frame. Choose a
positive subpopulation $W$ of these on the same side of the line. Pass to horizontally
separated positive pieces of $V,W$ since neither horizontal sublimit has atoms, and
arrange $W$ to the right.

There are $\gtrsim n^3$ matches inside the rectangle $V\times W$. Use reversing motions
taking $V$ sites to $V$ and $W$ sites to $W$. With notation as in Section~\ref{sec:3.4}
the matrix satisfies $a\to1$ uniformly by the separated positive horizontal gaps. In a
mixed match
\[
         b(x_W-x_V)=y_{W'}-y_{V'}+a(y_W-y_V),
\]
so $|b|\gtrsim w$ by the common sign on $W$. Subtract the ordinate equations for two
$V$-to-$V$ agreements at such a motion. Their source abscissae must differ by $o(1)$,
uniformly. Let $k,m$ be the respective $V$ and $W$ agreement counts. Summing over
contributing motions gives $\sum k(k-1)=o(n^3)$ by the horizontal law and at most $3n$
targets per source pair, while $\sum m(m-1)=O(n^3)$. Where $k+m>T$ we have
$\sum(k+m)=O(n^3/T)$ on that list. Cauchy--Schwarz thus gives $\sum km=O(n^3/\sqrt
T)+o_T(n^3)$ there. The rest cost $o_T(n^3)$ by Section~\ref{sec:3.3} on the union of
the two agreement lists. This contradicts the lower bound on sending $T$ to infinity.
The claim of Section~\ref{sec:3.1} follows.

\section{Finding a rescaling with no mass on lines}\label{sec:4}
\running{Separated scales}
The difficulty in finding useful coordinates is that a bounded image
of the whole set could converge to a point. We follow concentrations through
successively smaller scales. The key issue is whether the information needed
to identify a length can keep increasing faster than the information in
the projections of the corresponding points. A weighted incidence estimate
will prevent this.

\textbf{Claim.} Given a growing sequence of strict real configurations with $D(P)\le
Cn$, along a subsequence there are similarities and subsets of size at least $c n$ with
fixed $c>0$ which lie in the unit disk in the resulting coordinates and whose empirical
probabilities converge to a measure giving zero mass to every line.

By Section~\ref{sec:3} and its thinning rule, any bounded positive subpopulation in any
moving similarity frame whose limiting law has a nonatomic component would suffice. Thin
to the nonatomic part and dilate the bounded region into the unit disk. Assume for
contradiction that no such chart exists, even after passage to subsequences.

\subsection{A tree of separated sets}\label{sec:4.1}

For a population of size $\alpha n+o(n)$, $\alpha>0$, choose a smallest disk containing
at least nine tenths of its members, with center $o$ and radius $s$, positive for large
$n$. All its site radii about $o$ are covered by $O_{C,\alpha}(1)$ intervals of length
$6s$. Indeed a site used as a pin toward the disk gives at least a fixed multiple of $n$
labels, including zero, within $s$ of its radius. A maximal $3s$-separated list of site
radii therefore has bounded size. Assign the sites to covering intervals, pass to
limiting proportions, discard groups with $o(n)$ members, and let $R$ be the maximum of
$s$ and the surviving representative radii. In units $R$ about $o$ the resulting
population is bounded. A weak limit has at least two support points. For bounded $R/s$ a
point mass limit would put more than nine tenths of the original population in a smaller
disk. When $R/s\to\infty$, the central nine tenths collapse to zero and a positive group
has normalized radius tending to one. We may take a subsequence in one of these cases.

By assumption the limit is purely atomic. It has finite support. As in
Section~\ref{sec:3}, every pin distance law from the support is bounded by the same
finite measure. Each atom $z$ therefore permits only a finite list of distances from $z$
to the support, since each such distance has mass at least the mass of $z$ in the
corresponding pin law. Use two distinct atoms and intersect their finite lists of
circles. Thus, discarding $o(n)$ sites, we split this population into finitely many
positive children of diameter $o(R)$ with distinct limiting centers in $R$ units.

Apply this first to the full population. Use the positive children as disjoint roots. At
every next step prepare the same construction on each current cell and take the largest
current $R$ as the common scale $S_j$, beginning at $j=1$. Pass to limiting ratios.
Cells with $R$ comparable to $S_j$ are split as above. Those with $R=o(S_j)$ are kept as
one child, after the negligible deletions which make their diameters $O(R)$. Choose all
limiting centers and bearings by further subsequences as necessary. Every new cell has diameter $o(S_j)$. At the next step $S_{j+1}=o(S_j)$ since $R$ is bounded by a constant
times the input diameter. At least one genuine split occurs at every step. Diagonalize
over finite stages, retaining all fixed-stage conclusions. Thus we have the following
system.

\begin{itemize}
\item Distinct roots have separations much greater than $S_1$, root diameters negligible
relative to their separations, and limiting unit bearings $e_{ih}$ from root $i$ to root
$h$. The same properties hold for roots taken later as distinct cells of one fixed
generation, omitting the initial scales.
\item On each root the finite partitions at level $j$ give prefixes of infinite paths. Each
parent has a finite positive child list with distinct vector marks $v_C$ obtained by
dividing center differences from one reference child by $S_j$ and taking the limit. A
single child is allowed. Level-$j$ cells have diameter $o(S_j)$. Up to any fixed level
the site lists and all their properties apply simultaneously, allowing $o(n)$ removals.
\item Limiting masses give probability laws $\mu_i$ on the paths in each root by conditioning
on the root. These are the consistent cylinder probabilities on a compact metrizable
space. Every listed cell has positive probability.
\end{itemize}

For a fixed number of levels, the children are actual lists of
sites. In the limit the same finite choices label events in a probability
space. We will count equal lengths in the former and estimate their
probabilities in the latter. In particular $S_j$ is a sequence of
physical scales indexed by the growing configurations.

We next develop estimates for any fixed list of two or more such roots. We do not yet
require their path laws to be nonatomic.

\subsection{Comparing lengths at successive scales}\label{sec:4.2}

For each distinct pair of roots $i,h$ and each fixed level $j$, two paths $X,Y$ give a
coordinate $F_j(X,Y)$ equal to the sequence of distances between representatives of
their $j$-cells modulo $o(S_j)$. Use the additive group of real sequences modulo the
vector subspace of $o(S_j)$ sequences. The quotient is torsion-free. Representatives
chosen within a cell give the same coordinate. Take a diagonal subsequence on which
differences of all the countably many representative distance sequences divided by each
$S_j$ have extended real limits. Thus unequal values at level $j$ are separated
eventually by a positive multiple of $S_j$ for that fixed $j$. The relation $S_{j+1}=o(S_j)$ implies
$o(S_{j+1})\subset o(S_j)$, so projection from one quotient to the
previous one is well defined. The coordinates are consistent under
these projections, starting at a trivial $F_0$, and at each $j$
only finitely many values occur. Use $F$ for the full sequence.

Write $e=e_{ih}$. Changing the source child $C$ of a fixed parent to $C'$ changes $F_j$
by the class of
\begin{equation}\label{eq:4.1}
                           -e\cdot(v_{C'}-v_C)S_j .
\end{equation}
The analogous target change uses the positive sign. Indeed throughout the line segments
joining sibling representatives the bearing between the roots approaches $e$, so apply
the mean-value theorem to ordinary distance. The shift in \eqref{eq:4.1} is independent
of the whole target, including its parent.

There is a probability $\lambda$ on the compact space of consistent distance sequences
with these properties, for fixed constants $C_0,C_1$ independent of $j$.
\begin{itemize}
\item For every source path $p$ in root $i$ the row law $\nu_p$ of $F(p,Y)$ for $Y\sim\mu_h$
satisfies $\nu_p\le C_0\lambda$. Both orders and all indicated pairs use the same
$\lambda$.
\item The number of physical labels used on a fixed level-$j$ cell product, or on any union of
products with the same coordinate $s$, is at most $n(C_1\lambda_j(s)+o(1))$, where
$\lambda_j(s)$ denotes the marginal atom at $s$. These bounds use the retained site
lists.
\end{itemize}

To see this, let a finite truncation grow sufficiently slowly with $n$ to keep the
earlier size and error assertions and the preceding separations. In particular all
realizations on the lists of one true label have identical coordinates through the
truncation by separation versus the uniform $o(S_j)$ cell errors at each fixed level.
For each true label used between roots choose one realizing edge and extend the two
prefixes to arbitrary paths. Put mass $1/n$ on their distance sequence. Total mass is at
most $C$ and bounded below by the pin cap from one positive root toward another. Pass to
a weak limit and normalize. This gives the label bound on every fixed cylinder. The row
domination follows by choosing a pin in each prescribed source prefix and counting at
most three target partners per true label, first on cylinders, then on Borel sets. The
same domination, with changed constants, holds for any fixed positive restriction of a
target law and renormalization.

For later use restrict the roots simultaneously as follows. Fix $\epsilon>0$ so small
that $24\epsilon$ times the number of roots is below $1/20$. In each root choose a
compact set of $\mu_i$-mass at least $1-\epsilon$ on which all its row maps to other
roots are continuous in total variation. They are Borel maps to a separable
$L^1(\lambda)$ space by domination, since variation distances can be tested on the
countable cylinder algebra. Use Lusin's theorem. Write $P_i$ for the renormalized
restrictions and keep only their supports. The restricted row probabilities, again
denoted $\nu_p$, change by at most $\epsilon$ in total variation (here the supremum over
measurable events). They still satisfy the domination with a fixed enlarged $C_0$. By
uniform continuity before restriction choose one common fixed $j_0$ so that in every
source cell at that level, called a patch, the new rows to each target differ by at most
$3\epsilon$ pairwise. For each fixed finite truncation physical lists can be thinned to
sizes between $c_0 nP_i(C)$ and $2c_0 nP_i(C)$ for every positive cell $C$, with one
fixed $c_0>0$ independent of the truncation. Take $c_0$ sufficiently small by bounded
domination of the new probabilities by the original root masses, and approximate at the
last level. No thinning simultaneous at infinitely many levels is needed. In particular
we first hold a depth fixed, take sufficiently large physical sets there, and only then
use bounds on the limiting probabilities that are uniform in the depth.

\subsection{Information along a random path}\label{sec:4.3}

For $X$ in root $i$ write $a_i(j)=-\log P_i(X_j)$, where $X_j$ is its $j$-prefix. At a step $m$ and a bearing $e$ from $i$ let $q_{i,e,m}$ denote the law of the projected
child mark $e\cdot v_C$ conditional on the source parent $X_{m-1}$. Put
\[
              b_{i,e}(j)=-\sum_{m=1}^j\log q_{i,e,m}(e\cdot v_{X_m}),
              \qquad r_{i,e}(j)=e^{-b_{i,e}(j)}.
\]
Both information values start at zero. For any two nonparallel bearings $e,f$ at $i$ we
have almost surely, simultaneously at all $j$,
\begin{equation}\label{eq:4.2}
                      a_i(j)\le b_{i,e}(j)+b_{i,f}(j)+O(1).
\end{equation}
The error is a finite random upper bound. Indeed the exponential of the left minus the
two $b$ values is a nonnegative supermartingale starting at one. Its conditional
expected multiplier is the sum over positive children of the products of their two
projected probabilities, at most one by injectivity of the pair of projections. For any
such supermartingale the probability of ever reaching $T$ is at most $1/T$, by stopping
at the first crossing or a finite terminal time, then letting that time grow.

At a source patch for a given target, call $m>j_0$ active if some positive parent in the
patch has two positive children with distinct projected marks along the bearing $e$. Let
$t_{i,e}(j)$ count these levels through $j$ in $X$'s patch. An increase in $b$ beyond
$j_0$ requires activity.

Choose independent paths $X\sim P_i$ and $Y\sim P_h$ in different roots.
The information in the observed length at level $j$ is
$L_j=-\log\lambda_j(F_j(X,Y))$, which is finite almost surely. Use the history $(X_j,F_j)$
through step $j$. Conditional on the previous history, the new coordinate is a sum $s+z$
of independent terms. Here $s$ is the shift in \eqref{eq:4.1} from a reference child in
the source parent and has the projected probabilities $q$. The term $z$ is the
coordinate using that reference child and the target conditioned on the previous
coordinate, with law denoted $\rho$. The previous coordinate depends only on the source
parent and the target, so the next source child is independent of this conditioned
target. Let $Q$ be the conditional distribution from $\lambda_j$ in the
previous-coordinate fiber, extended by zero elsewhere.

We use the following strict convolution bound on this additive group for finite
probabilities $q$ and $\rho$ and any probability $Q$,
\begin{equation}\label{eq:4.3}
          \sum_{s,z} q(s)^{3/4}\rho(z)^{3/4}Q(s+z)^{1/2}
                              \le e^{-\gamma \mathbf{1}_{\max\rho\le1/2}},
                              \qquad\gamma=1/5000 .
\end{equation}
By Cauchy--Schwarz first against $\sqrt Q$ and then inside each sum fiber, its left side
squared is at most
\[
       \sum_u(q*\rho)(u)H(u),\qquad H(u)=\sum_s\sqrt{q(s)\rho(u-s)}\le1 .
\]
Order the finite rational span of the supports compatibly with addition by a
lexicographic order on a basis. For $\max\rho\le1/2$ let $s_0,z_0$ be the first points
at which the two cumulative probabilities reach $1/16,1/4$ respectively. If $u\le
s_0+z_0$, then the reflected law $s\mapsto\rho(u-s)$ gives $s<s_0$ mass at least $1/4$,
since $\rho\{z>z_0\}\ge1/4$. The original $q$ mass there is at most $1/16$. Comparing
norms of the square roots on this set gives $2-2H(u)\ge(1/2-1/4)^2$. These $u$ have
convolution mass at least $1/64$, giving the upper bound $1-1/2048$ on the square and
proving \eqref{eq:4.3}.

Define
\[
 Z_j=\lambda_j(F_j)e^{b_{i,e}(j)},\qquad
 R_j=\lambda_j(F_j)/\nu_{X,j}(F_j),\qquad
 D_j=\sum_{m=1}^j \mathbf{1}_{\max\rho_m\le1/2},
\]
where $\nu_{X,j}$ is the $j$-marginal of the row at $X$ and $\rho_m$ is the reference
law before the $m$-th transition. The previous row probability is constant on the
prescribed source parent because the previous distance coordinate depends only on that
prefix and the target prefix. The one-step ratios for $Z$ and $R$ are $Q(s+z)/q(s)$ and
$Q(s+z)/\rho(z)$, since after fixing the child the target coordinate
law is a translate of $\rho$. Raising their product to the power
$1/4$ and weighting it by $q(s)\rho(z)$ gives precisely the summand in
\eqref{eq:4.3}. Therefore $e^{\gamma D_j}(Z_jR_j)^{1/4}$ is a nonnegative supermartingale by
\eqref{eq:4.3}. It starts at one, and $R_j\ge1/C_0$. The maximal inequality yields
almost surely
\begin{equation}\label{eq:4.4}
                           L_j\ge b_{i,e}(j)+4\gamma D_j-O(1)
\end{equation}
simultaneously at all levels. The same inequality in the opposite order uses the same
$L_j$.

\textbf{Active levels.} At any active $m$ and for every $p$ in the given patch,
$\nu_{p,m}$ differs from its own translate by a nonzero shift in the kernel of the
preceding projection by at most $6\epsilon$ in total variation. Take two source paths in
the support witnessing activity. Their $m$-rows are translates by \eqref{eq:4.1}, and
each is within $3\epsilon$ of $p$'s row. For any discrete probability the distance to
its translate by this shift is at least the sum over previous-coordinate fibers of their
largest individual masses. Indeed each orbit of the translation is infinite and stays
within one fiber, and half the sum of absolute consecutive differences along an orbit
bounds its largest atom. Thus
\[
                         \mathbb E_Y[\max\rho_m\mid X=p]\le6\epsilon .
\]
The expectation here sums over previous fibers with their actual probabilities in
$p$'s row, and the maximum conditional mass is unchanged by translating from the
reference to the actual child. By Markov at each active level and then on the number of
failed tests, for any $j$ selected from $p$ alone and with $t=t_{i,e}(j)>0$,
\begin{equation}\label{eq:4.5}
                     \Pr_Y(D_j<t/2\mid X=p)\le24\epsilon .
\end{equation}
This also permits the target index to be chosen as a function of $p$ alone. There is no
assumption of independence across levels.

\subsection{Excluding atoms and finding transverse directions}\label{sec:4.4}

A consequence for any two separated roots is useful. A nonatomic source path law is
impossible if at all sufficiently late steps every positive sibling pair has different
projection onto the bearing to the other root. The statement applies after any fixed
positive restrictions on the two path spaces and renormalization. Indeed apply the row
construction and compact restrictions of Section~\ref{sec:4.2} to those laws.
Injectivity gives $b_{i,e}(j)=a_i(j)+O(1)$ by a finite initial discrepancy. Every target
pin sees the whole source prefix $X_j$ at the same coordinate $F_j$, so the row
domination in that order gives $L_j\le a_i(j)+O(1)$. By \eqref{eq:4.4} the $D_j$ are
almost surely bounded. Yet in every positive source patch infinitely many levels must be
active by nonatomicity and the assumed injectivity. Sending deterministic $j$ to
infinity contradicts \eqref{eq:4.5}.

We show that all original root laws in Section~\ref{sec:4.1} are nonatomic. For this
paragraph use the row domination before compact restriction. Suppose a root has an atom
$p$ of positive mass and take a different root $H$ with bearing $e$ from $p$'s root.
For any support path $y$ in $H$, the distance sequence $F(p,y)$ is a $\lambda$-atom of
mass at least $\mu\{p\}/C_0$ by the pin $y$, first on each prefix and then by continuity
from above. Thus $H$ divides into finitely many closed classes with identical distance
sequences to $p$, separated at a finite level. Within a positive class, distinct sibling
marks have differences perpendicular to $e$ by \eqref{eq:4.1}. If the class had a
nonatomic part, restrict to it and take a split into two positive descendants. Use them
as new roots, retaining the restricted laws. Their bearing is perpendicular to $e$.
Every later sibling difference within the restriction is parallel to this bearing and
has nonzero projection. This contradicts the preceding paragraph.

Every such class is in fact finitely supported. Otherwise take a prefix with infinite
support which splits into at least two positive children with one of them, $U$, still of
infinite support. It exists by finite branching and the first genuine split of the
infinite support. Choose an atom in another child. Using the two children as separated
roots, distinct paths in $U$ give different distance sequences to this atom by
\eqref{eq:4.1} at the first divergence, since the projection is nonzero. This
contradicts the same finite-list consequence of an atom. Thus $H$ has finite support.
Now an atom in $H$ gives finite support in every other root, including the original one.
This contradicts infinitely many genuine splits with all cells positive.

Finally take a genuine split in one tree and two positive children. In each of these
children some later sibling difference must be nonparallel to their mutual bearing, by
the first paragraph. On each side take such a pair of positive children at that later
split. These four subtrees give four separated nonatomic roots. For subsequent levels
use the old simultaneous scales after both chosen splits. Each root has one bearing
within its side and a nonparallel one across the original split.

For precision about this last change of roots, if the later splits are at different
levels, take one positive descendant of each earlier child at the level of the later
split. This preserves the within-side direction and the cross direction, since
subsequent diameters are negligible at the earlier split scale. For the rest of the
proof use just the resulting four roots and build Sections~\ref{sec:4.2}--\ref{sec:4.3}
with them afresh.

\subsection{A weighted count of equal lengths}\label{sec:4.5}

Fix an ordered root pair $i,h$ with bearing $e$ and a level $j$. On each side merge
siblings at \emph{level $j$ only} with identical projection onto the bearing. For $X$
the merged cell $A$ has mass $p_A$ and projected path probability $r_A=r_{i,e}(j)$
common to all members, with
\begin{equation}\label{eq:4.6}
           -\log p_A=a_i(j-1)+b_{i,e}(j)-b_{i,e}(j-1).
\end{equation}
Likewise for $B$ on the target side. These cells still determine $F_j$ by \eqref{eq:4.1}
and have diameter $O_j(S_j)$. Put $\lambda_{AB}=\lambda_j(F_j(A,B))$ and
$m_{AB}=\max(-\log p_A,-\log p_B)$. For $0<u\le1$ we claim the following bound with
constant independent of $j$,
\begin{equation}\label{eq:4.7}
 \Pr_{X,Y}\left\{\lambda_{AB}\le u\min\left(
      \sqrt{r_A r_B},\ \frac{\sqrt{\min(p_A,p_B)}}{(1+m_{AB})^4}\right)\right\}
                                  \ll u .
\end{equation}

Mark the indicated cell pairs and use the physical thinnings in Section~\ref{sec:4.2}.
For fixed $j$ all sizes and coordinates with positive probability are in finite lists.
In particular $\lambda_{AB}>0$ by domination. The count $J_{AB}$ of equal comparisons
inside the rectangle $A,B$, using assignments internal to $A$ and $B$, is at least a
constant times $n^3p_A^2 p_B^2/\lambda_{AB}$ by Cauchy--Schwarz and the label bound.
Take $n$ sufficiently large for this fixed $j$. Use reversing motions, deleting the
exceptional assignments of Section~\ref{sec:2.5} at total cost $O(n^{2.12})$, negligible
for each fixed nonempty product. Thus for the surviving counts,
\begin{equation}\label{eq:4.8}
              \sum_{\mathrm{marked}}p_Ap_B
                   \ll n^{-3}\sum_{\mathrm{marked}}
                              \frac{\lambda_{AB}}{p_A p_B}J_{AB}.
\end{equation}

Write $k_A(g),k_B(g)$ for the numbers of surviving internal agreements in these cells at
a contributing reversing motion. Then
\begin{equation}\label{eq:4.9}
                    \sum_{A:k_A>0}r_A\le1,\qquad
                    \sum_{B:k_B>0}r_B\le1 .
\end{equation}
To see this, an orientation-reversing plane isometry has linear part a reflection. In
coordinates parallel and perpendicular to its axis of reflection it acts by
$(x,y)\mapsto(x+c,2d-y)$ for some $c,d$. A displacement $O_j(S_j)$ puts the source
within $O_j(S_j)$ of the axis $y=d$. A match between the separated roots fixes its
limiting unoriented bearing as $e$, since the source sites on the two sides are much
farther apart than $S_j$. If two touched cells on a side first diverge at a level $l<j$,
the limiting direction of their source difference is given by the sibling difference at
$l$ and must be parallel to $e$ since $S_j=o(S_l)$. In particular their projected child
marks differ. At the last level they differ by the merger rule. For fixed $j$ these
conclusions hold for all large $n$ by finite choice of cells, passing to a contrary
subsequence if necessary. Thus among touched children at every parent only distinct
projected values occur, whose conditional probabilities sum to at most one. Summing
their products down the tree gives \eqref{eq:4.9}.

For comparisons with $k_A,k_B\ge2$ use the first threshold in \eqref{eq:4.7} on the
right side of \eqref{eq:4.8}. At each contributing motion
\[
 \left(\sum_{A:k_A\ge2} \frac{\sqrt{r_A}}{p_A} k_A\right)^2
                          \le 2\sum_A\frac{k_A(k_A-1)}{p_A^2}
\]
by \eqref{eq:4.9}. The right side summed over motions is $O(n^3)$, since two sources in
$A$ and a first target there leave at most three second targets, and specify the motion.
Thus before division by $p_A^2$ the cost for $A$ is $O(n^3p_A^3)$. Use the corresponding
bound on $B$ and Cauchy--Schwarz over motions to obtain $O(u)$ in \eqref{eq:4.8}.

For the rest at least one cell has singleton agreement count at the motion. Group the
two cell lists by $p_A\in(p/2,p],p_B\in(q/2,q]$, $p=2^{-k},q=2^{-l}$ with $k,l\ge0$. The
line counts are $O(n^2p), O(n^2q)$ by summing squared cell sizes. At a motion in the two
lists there are at most $2/p+2/q$ agreements in singleton cells. The remaining
comparison count in these two classes is thus
\[
                        O\left(n^3\frac{pq}{\sqrt{\min(p,q)}}(1+k+l)\right).
\]
Indeed batch the larger line list in pieces of the smaller allowance, retaining the
whole smaller list. At richness $d$ within one batch union the cost is
$O(\min(d^2,d(1/p+1/q)))$, testing singleton status in the original surviving list.
Apply \eqref{eq:2.11} for each batch, as $n^2\min(p,q)\gg n^{1.98}$ for large $n$ at
fixed $j$. Summing dyadically and then over the $O(\max(p,q)/\min(p,q))$ batches gives
this bound. Multiply by $n^{-3}$ times the second threshold in \eqref{eq:4.7} divided by
$p_Ap_B$ to get $O(u(1+k+l)^{-3})$ in \eqref{eq:4.8}. The double series converges. Thus
\eqref{eq:4.7} holds uniformly in $j$, though the physical $n$ needed for its proof can
depend on $j$.

\subsection{The first threshold crossing}\label{sec:4.6}

Sample one independent path in each of the four roots with its restricted law. With
probability at least 0.9 all of \eqref{eq:4.2} and \eqref{eq:4.4} hold simultaneously
for all ordered pairs and at all levels with the same fixed error bound $B$ by the
maximal inequalities. Independently sample $\ell$ uniform on $[K,2K]$, where $K$ tends
to infinity.

For each root $i$ let $j_i$ be the first level at which any of its projected information
values $b_{i,e}$ reaches $\ell$. Use a fixed tie rule to choose the bearing $e$ and its
target $h$. This depends only on the path in $i$ and the threshold. By nonatomicity
$a_i(j)\to\infty$ almost surely, so \eqref{eq:4.2} gives finite crossing levels. The
associated activity counts $t=t_{i,e}(j_i)$ go to infinity uniformly in the possible
crossings. In fact the first $T$ active levels in each of finitely many patches and
directions form a fixed finite list, allowing fewer if necessary, and $b$ on these and
up to $j_0$ has a fixed finite maximum. A crossing beyond $j_0$ requires an active
level.

The next step uses the individual stopping decisions.
Apply \eqref{eq:4.5} separately at each root's chosen level, before comparing the
levels. The selected level and direction for a given source are independent of its
target path. This independence need not hold after selection of the global earliest
level. With probability at least 0.9 we have $D_{j_i}\ge t_{i,e}(j_i)/2$ at all four
choices by a union bound. The construction of the choices is essential to this
application. In addition, writing $b=b_{i,e}(j_i)$, with probability tending to one
every choice satisfies
\begin{equation}\label{eq:4.10}
                        t\ge (100/\gamma)\log K
                            \quad\text{or}\quad b-\ell\ge100\log K .
\end{equation}
Indeed condition on the paths. For a fixed bearing there are at most $(100/\gamma)\log
K$ active levels with smaller $t$. Their $b$ values on the path are fixed, so exclude
intervals of length $100\log K$ immediately below them. Over all roots and bearings this
costs probability $O((\log K)^2/K)$.

On the intersection of these events, take the globally earliest crossing, in root $i$ at
level $j=j_i$ with target $h$. Put $b=b_{i,e}(j),\ b'=b_{h,-e}(j),\ L_*=L_j,\
t=t_{i,e}(j)$. Then
\[
                     L_*\ge b+2\gamma t-B,\qquad L_*\ge b'-B .
\]
All $b$ values in both roots at the preceding level were below $\ell$. Apply
\eqref{eq:4.2} at that level with the chosen bearing and a nonparallel one at each root.
The merger formula \eqref{eq:4.6} gives
\[
                   -\log p_A\le\ell+b+B,\quad
                   -\log p_B\le\ell+b'+B,\quad
                   m_{AB}\le\ell+L_*+2B .
\]
Thus the log of the first threshold factor $\sqrt{r_A r_B}$ in \eqref{eq:4.7} divided by
$\lambda_{AB}$ is at least $\gamma t-B$. The log of the second factor divided by
$\lambda_{AB}$ is at least
\[
               (L_*-\ell)/2-B-4\log(1+\ell+L_*+2B).
\]
Both lower bounds exceed $\gamma t/4$ for all sufficiently large $K$. Indeed
\eqref{eq:4.10} gives $L_*-\ell\ge\gamma t+100\log K-B$, and the last expression is
increasing in $L_*\ge\ell$ at large $K$. At the lower endpoint use
\[
               \log(1+2\ell+\gamma t+100\log K+B)
                                   \le\log(6K)+\gamma t/(6K).
\]

We have found with probability bounded below a patch, ordered root pair and active level
with $t$ tending to infinity satisfying the event in \eqref{eq:4.7} for $u=e^{-\gamma
t/4}$. In each patch and ordered root pair there is at most one active level per $t$.
Each patch event is contained in the unrestricted event on that root pair at that level.
Thus \eqref{eq:4.7}, summed over the fixed patches and root pairs and $t\ge T$, bounds
this probability by $O(\sum_{t\ge T}e^{-\gamma t/4})$. Let $T\to\infty$ to contradict
the positive lower bound. This excludes the tree, and proves the claim of this section.

The fraction retained can depend on the subsequence. For the
contradiction it suffices to have any fixed positive fraction on one
subsequence.

\section{Two projection lemmas}\label{sec:5}
\running{Projections}
The first lemma excludes small projections in many directions even when the
point set is allowed to depend on a short list of directions. The second
lemma supplies the transversality needed to find such projections from
distance data. Both will be used in Section~\ref{sec:6}.

\subsection{Small projections of dense graphs}\label{sec:5.1}

For a real set $E$ write $P_r(E)$ for the number of half-open mesh intervals of length
$r$ meeting $E$. Bounds for covers by intervals of length $O(r)$ give the same upper
bounds up to constants.

\textbf{Lemma.} Suppose $r\to0,\ N=r^{-s}\to\infty,\ 0<s\le s_0<1$. There cannot be the
following data, with all $o(1)$ uniform over interval and list choices.

\begin{itemize}
\item Finite $r$-separated sets $A,B$ in a fixed bounded interval, $|A|,|B|\le N^{1+o(1)}$,
with $|B\cap I|\le N^{1+o(1)} l^s$ for intervals $I$ of length $r\le l\le1$.
\item A finite $C\subset[1/2,2]$ with probability $\nu$ satisfying $\nu(I)\le N^{o(1)} l^s$
for such intervals.
\item For every list of at most six elements of $C$, there is a graph $G\subset A\times B$ of
size at least $N^{2-o(1)}$ such that
\[
                 P_r\{a+u b:(a,b)\in G\}\le N^{1+o(1)}
\]
for $u=1$ and all the listed $u$.
\end{itemize}

The graph may depend on the list. We first turn its projection bound
into estimates for sums of dilates of a large subset of $B$. That
subset may change from list to list. The next count takes place in
the fixed set $B^4$, permitting comparison across lists. Finally a gap
among ratios of differences gives a slope that violates the count. Fixed constants are absorbed in $N^{o(1)}$ since
$N\to\infty$.

\textbf{Step 1.} For one such list, including 1 among the tests, there exists $D\subset
B$ of size $N^{1-o(1)}$ or larger such that
\begin{equation}\label{eq:5.1}
                            P_r(D-uD)\le N^{1+o(1)}
\end{equation}
for all the tests simultaneously. Choose $K=N^{o(1)}\to\infty$ so that the cardinality
upper bounds and projection bounds are at most $KN$, and $|G|\ge N^2/K$. Call an ordered
pair in $B$ bad if its common neighborhood has size less than $N/K^{12}$. For $V$ the
neighborhood of a uniform vertex of $A$,
\[
  \mathbb E |V|^2\ge N^2/K^4,\qquad
  \mathbb E \#\text{bad in }V^2\le |B|^2 N/(K^{12}|A|)\le N^2/K^8,
\]
using $|A|\ge N/K^2$. Fix $V$ with squared size minus 32 times this bad count at least
$N^2/(2K^4)$. Remove vertices having more than $|V|/4$ bad partners in $V$ to leave a
set $D$ of size at least $7|V|/8$. For each $x,y\in D$ there are at least $|V|/2$
choices of $z$ in $V$ good with both. Taking common neighbors $a$ of $x,z$ and $b$ of
$z,y$ gives at least $N^{3-o(1)}$ paths satisfying
\[
                        x-u y=(a+x)-(a+z)+(b+z)-(b+u y).
\]
With $x$ fixed, a tuple of four mesh entries on the right permits only $O(1)$ paths
$(a,z,b)$ by successive $r$-separation. It also determines the left bin to within $O(1)$
choices. Taking one witness $x,y$ per left bin, and counting the $N^{4+o(1)}$ possible
tuples, gives \eqref{eq:5.1}.

For two tests $u,v$ we also have $P_r(D-uvD)\le N^{1+o(1)}$. For a representative
difference per bin insert an intermediate element of $uD$. This gives $|D|$
representations by a sum from $D-uD$ and $u(D-vD)$, with bounded multiplicity in mesh
bins since $uD$ is $r/2$-separated. Each pair of bins determines the original bin up to
a bounded number of choices. Use \eqref{eq:5.1} and bounded scaling.

Every sum of a fixed number of signed dilates of $D$ by $1,u,uv$, allowing different
tests in the list, has mesh count at most $N^{1+o(1)}$. For each unsigned dilate $U$
take a maximal set of centers $z\in U$ with the mesh sets of $z-D$ pairwise disjoint.
Each such set has $|D|$ entries and the union lies in the mesh of $U-D$, of size
$N^{1+o(1)}$ by the preceding estimates and reflection. Thus at most $N^{o(1)}$
translates of $D-D+[-2r,2r]$ cover $U$ by maximality. It remains to bound fixed sums of
$D-D$.

Take $E$ the integer mesh indices of $D$. Then $|E|=|D|$ and $|E-E|\le3P_r(D-D)$. Choose
a nonempty $Z\subset E$ minimizing $K_1=|Z-E|/|Z|\le N^{o(1)}$. For a finite integer set
$V$, $|Z-E+V|\le K_1|Z+V|$ by adding translates successively, subtracting at least
$K_1|W|$ on the covered part $W\subset Z$ of a new translate as in
Section~\ref{sec:2.3}. Hence $|Z-mE|\le K_1^m|Z|$ for every fixed positive integer $m$
by iteration. Inserting $Z$ between two copies of $mE$ gives $|mE-mE|\le |Z-mE|^2/|Z|$
by the same intermediate-element count, here exactly. Passing back to real bins costs a
bounded factor for fixed $m$. This proves the sum bound.

Call $w$ admissible if it is a sum of at most eight signed products of two members of
one list of at most six elements of $C$, also allowing factors 1. Then for each such $w$
some $D$ as above satisfies
\begin{equation}\label{eq:5.2}
                           P_r(D-wD)\le N^{1+o(1)},
\end{equation}
by containing the dilate by a sum in a sum of dilates. Also $P_r(d_2D-d_1D)\le
N^{1+o(1)}$ when each $d_i$ is a difference of two $C$ values in the same list.

\textbf{Step 2.} Choose $0<\gamma<1/16$ so $1-4\gamma>s_0$, and put $\tau=\gamma/4$. For
every interval $I$ of length $r\le l\le O(1)$, the admissible $w$ in $I$ have covering
bound
\begin{equation}\label{eq:5.3}
                    P_{r^{1-\tau}}(\{w\text{ admissible}\}\cap I)
                                         \le N^{1+o(1)}l^s.
\end{equation}
For each $w$, \eqref{eq:5.2} and Cauchy--Schwarz give at least $N^{3-o(1)}$ quadruples
in $B^4$ with
\[
                         |x-x'-w(y-y')|\le r.
\]
Those with $|y-y'|\le r^\tau$ contribute $O(N^{3-\tau+o(1)})$ by the interval bound for
$y'$ and separation for $x'$. For the rest each quadruple pays for at most $O(1)$
members of an $r^{1-\tau}$-separated set of slopes. Given $x,y,y'$, the allowed $x'$ are
in an interval of length $O(l)$, giving $O(N^{1+o(1)} l^s)$ choices. Sum over the
separated slopes, then take a maximal separated set to prove \eqref{eq:5.3}.

Consider
\[
              R=\{(c_1-c_2)/(c_3-c_4): c_i\in C,\ |c_3-c_4|\ge r^\gamma\}.
\]
Then $P_{r^{1-3\gamma}}(R\cap[0,1])\le N^{1+o(1)}$. Indeed for $w=d_1/d_2$ in this set
use the estimate on $d_2D-d_1D$ to count $N^{3-o(1)}$ quadruples in $B^4$ with
\[
                        |x-x'-w(y-y')|\le r^{1-\gamma}.
\]
For $|y-y'|<r^{2\gamma}$, given $x,y$ there are $O(N^{1-2\gamma+o(1)})$ choices of $y'$
and then $O(N^{\gamma+o(1)})$ choices of $x'$ by the interval bounds. These are
negligible. Each remaining quadruple specifies $w$ to $O(r^{1-3\gamma})$, proving the
bound by the same separated-set count. The quadruples here and in \eqref{eq:5.3} are in
the same entire $B^4$, regardless of the list.

\textbf{Step 3.} By the interval bound on $\nu$, for large $N$ the set $R$ contains 0
and 1. Put $q=r^{1-4\gamma}$. For some $b\in R\cap[0,1]$ one of $b/2,(b+1)/2$, denoted
$w$, has distance at least $q$ to $R$. Otherwise both half-images of every such $b$
could be approximated in $R\cap[0,1]$ to error below $q$, replacing exterior
approximants by the endpoints. Iteration would approximate every finite dyadic expansion
in $[0,1]$ with error at most $2q$ by the geometric series. Thus $R\cap[0,1]$ would need
$\gtrsim1/q$ intervals at mesh $r^{1-3\gamma}$. This contradicts Step 2 since
$1-4\gamma>s_0$, also when $s$ tends to zero.

Use $b=(c_1-c_2)/(c_3-c_4)$ to write $w=e_1/e_2$, where $e_2=2(c_3-c_4)$ and
$e_1=c_1-c_2$ or $c_1-c_2+c_3-c_4$. Then $2r^\gamma\le|e_2|\le3,\ |e_1|\le|e_2|$. Every
element of $e_2 C+e_1 C$ is admissible, with at most six $C$ values and eight products
needed. Its range is in an interval of length $O(|e_2|)$, hence its covering at mesh
$r^{1-\tau}$ is at most $N^{1+o(1)} |e_2|^s$ by \eqref{eq:5.3}.

Take independent $x,y,x',y'$ of law $\nu$. If
\[
                      |e_2(x-x')+e_1(y-y')|\le r^{1-\tau},
\]
we must have $|y-y'|<r^\gamma$. Otherwise the ratio $(x'-x)/(y-y')\in R$ lies within
$r^{1-\tau-2\gamma}<q$ of $w$. Given $x,y$ the probability for $y'$ is at most
$N^{-\gamma+o(1)}$. Given also $y'$ the probability for $x'$ is at most
$O(N^{o(1)}(r^{1-\tau}/|e_2|)^s)$. The collision probability is thus at most
$N^{-1-\gamma+\tau+o(1)}|e_2|^{-s}$, contradicting the reciprocal lower bound from the
covering by Cauchy--Schwarz. This proves the lemma.

\subsection{Four squared distances}\label{sec:5.2}

For a probability giving every line zero mass on a bounded plane set, fix two different
support points $p_0,c$. There are three further distinct support points $a,b,d$ so that
near $p_0$,
\[
        u=|x-a|^2,\quad v=|x-b|^2,\quad
        F(u,v)=|x-c|^2,\quad G(u,v)=|x-d|^2
\]
give nonsingular input coordinates $u,v$, all four first partials of $F,G$ nonzero, and
\begin{equation}\label{eq:5.4}
                      \partial_v\log|F_u/F_v|
                         \ne\partial_v\log|G_u/G_v|.
\end{equation}
Choose $a$ off the line $p_0c$ and $b$ off the lines $p_0a,p_0c$. Normalize by a
similarity to $p_0=0,a=(1,0),b=(B,H)$ with $H\ne0$. For an output anchor $(s,t)$ off the
lines through the origin to $a,b$, the partial ratio is
$\det(x-(s,t),x-b)/\det(x-a,x-(s,t))$. At zero the $v$ tangent with $u$ fixed is
$(0,-1/(2H))$. The derivative of the log absolute ratio, apart from this common nonzero
factor, equals
\[
               \frac{s-B}{Bt-Hs}-\frac{s-1}{t}
                         =\frac{s((1-B)t+H(s-1))}{t(Bt-Hs)} .
\]
If every eligible $d$ gives the derivative at $c$, the cleared quadratic vanishes on the
whole support because every line has zero mass and continuity. Its gradient at zero is
nonzero and parallel to $a$. Repeat with another $a$ of different direction and suitable
$b$. If both choices fail the two quadratics in physical coordinates have independent
gradients at $p_0$ and vanish on the support. The inverse function theorem then makes
$p_0$ isolated in the support, impossible for a probability giving every line zero mass.
This proves \eqref{eq:5.4}.

Shrink to disjoint open neighborhoods of the five points with all the preceding
nonsingularity and inverse bounds uniform. Take smooth coordinates on slightly larger
rectangles. Define $V$ by $F(u,V(u,s))=s$ and
\[
                            B_{u,u'}(s)=G(u',V(u,s)).
\]
These graphs are strictly monotone in $s$, and the derivatives in $u,u'$ are $-G_v
F_u/F_v,G_u$ respectively at the indicated arguments. At the central $u=u'$ the ratio
has nonzero $s$ derivative by \eqref{eq:5.4} and $V_s=1/F_v$. Thus the parameter
gradient of $B$ and the $s$ derivative of that gradient are independent there. For any
two distinct $s_1,s_2$ in the working interval,
\[
          (u,u')\longmapsto
          \left(B_{u,u'}(s_1),
                 \frac{B_{u,u'}(s_2)-B_{u,u'}(s_1)}{s_2-s_1}\right)
\]
has a uniform lower Lipschitz bound on the small convex parameter rectangle. The
derivative rows are the first gradient and the average of its $s$ derivative, uniformly
close to the rows of one invertible matrix. Integrate along parameter segments.
Consequently any two graphs vertically within $O(\delta)$ of two common points at
horizontal separation at least $\sqrt\delta/4$ have their parameter pairs within
$O(\sqrt\delta)$. For fixed $u$ one point determines $u'$ up to $O(\delta)$ by the
nonvanishing derivative $G_u$. These assertions persist for all anchor choices in the
prescribed neighborhoods.

\section{Close pairs at shrinking radii}\label{sec:6}
\running{Close pairs}

\textbf{Claim.} Suppose strict $n$-point sets of at most $Cn$ positive distances in the
unit disk have empirical probabilities $\mu_n$ tending weakly to a probability $\mu$
giving every line zero mass. For every fixed $0<D<1$, with constant allowed to depend on
the sequence,
\begin{equation}\label{eq:6.1}
           q_n(d)=\int \mu_n(B(x,d))\,d\mu_n(x)
                      \ll d^{2-D}\qquad(n^{-1/1000}\le d\le4).
\end{equation}
Equal sites are included. Section~\ref{sec:4} supplies the
hypothesis for a positive fraction of the sites along a subsequence,
using its own size as $n$.

We first control the mass of the square containing a typical point.
Failure would give too few occupied intervals for the distances
from several anchors. We obtain estimates at two resolutions, the
side length of a fine square and its square root. On a square of
the latter size the quadratic error in linearizing squared distance
is of the former size. This is what allows the use of the projection
lemma. In Section~\ref{sec:6.6} we control the possible contribution
of the exceptional points to the pair count.

\subsection{Information on moving grids}\label{sec:6.1}

Use half-open dyadic squares $Q_j$ of side $2^{-j}$ and set $I_j(x)=-\log\mu_n(Q_j(x))$
on sites. For any $j\to\infty$ with $2^{-j}\ge n^{-1/1000}$, we prove
\begin{equation}\label{eq:6.2}
                   \mu_n\{I_j<u j\log2\}\to0\quad(u<2).
\end{equation}
Let $\lambda=\lambda_n$ give mass $1/n$ to each distinct \emph{squared} distance
including zero. Its mass is bounded and it dominates every pinned empirical
squared-distance law up to factor 3.

Let $g_n(j)$ be the logarithm of the number of occupied squares. It is nondecreasing, at
most $2j\log2+O(1)$, and tends to infinity along the indicated sequences, since bounded
numbers of shrinking squares would give an atomic limit. For each fixed $0<\eta<1/2$,
with probability tending to one
\begin{equation}\label{eq:6.3}
                      (1/2-\eta)g_n(j)\le I_j\le(1+\eta)g_n(j).
\end{equation}
For the upper tail, there are $\exp(g_n(j))$ occupied squares
and each offending square has mass less than
$\exp(-(1+\eta)g_n(j))$. For the lower tail we use the three-anchor
observation from \cite{Pinned}. If the lower tail has positive mass
on a subsequence, choose sites in three heavy squares with triangle area bounded below.
This is possible since a positive mass cannot lie in neighborhoods of lines of widths
tending to zero, by compactness and the limit giving every line zero mass. More
explicitly take a first site, a second a fixed distance away and a third a fixed
distance from the line through them, using the uniform strip bound. For every site $p$,
its three squared distances to these anchors have mesh intervals of width $2^{-j}$ whose
fixed enlargements have $\lambda$-mass at least $\exp(-(1/2-\eta)g_n(j))/3$, by the
other sites of the corresponding heavy square. There are $O(\exp((1/2-\eta)g_n(j)))$
such intervals by bounded overlap. Some pair of the three displacement vectors at $p$
has determinant bounded below by the signed area identity. For this pair, its squared
distances up to mesh precision constrain $p$ to $O(1)$ grid squares. Indeed the
difference of squared lengths determines the projection along the anchor line to this
precision, and the perpendicular coordinate has modulus bounded below by the determinant
condition, allowing both signs. This covers all sites with $O(\exp((1-2\eta)g_n(j)))$
squares, impossible.

Suppose \eqref{eq:6.2} fails. Let $b$ be the lower limit of $g_n(j)/(j\log2)$ with both
$n,j$ tending to infinity in the given range. For $0<b<2$ take a sequence attaining this
liminf. For $b=0$ start with such a sequence, then at each $n$ minimize the same ratio
over earlier times from a fixed $j_0$ through $j$. Choose $j_0$ with at least two
occupied squares eventually. The minimizing times still tend to infinity, and we rename
them $j$. If $b=2$ take a sequence witnessing failure of \eqref{eq:6.2}. In every case
\[
               \liminf g_n(\lfloor a j\rfloor)/g_n(j)\ge a
                       \qquad(a\in\mathbb Q,\ 0<a\le1)
\]
by the liminf definition or the minimizing property. Take a subsequence giving limiting
distributions of $I_{\lfloor aj\rfloor}/g_n(j)$ for all these rationals, using
\eqref{eq:6.3} and monotonicity. Write $l(a)$ for their essential infima. Then $a/2\le
l(a)\le1$ and
\[
                       c=\inf_a l(a)/a\in[1/2,1],\qquad cb<2 .
\]
Indeed for $b=2$ a positive limiting probability of the failure gives $l(1)<1$.

Take arbitrarily small fixed $\eta<10^{-6}$ with reciprocal an even integer. Choose
$a_0$ rational with $l(a_0)<(1+\eta/4)c a_0$. Set
\[
                k=\lfloor a_0 j\rfloor,\quad \delta=2^{-k},\quad
                M=\exp(ca_0 g_n(j)).
\]
We have $M\to\infty,\ \log M/(k\log2)\to cb<2$, and $M=O(n^{.002})$. There is a union of
$k$-squares of mass bounded below by a positive constant depending on $\eta$ on which
\begin{equation}\label{eq:6.4}
      (1-\eta)\log M\le I_k\le (1+\eta)\log M,\qquad
                   I_{\lfloor ak\rfloor}\ge(a-\eta)\log M
\end{equation}
for all positive $a$ on the grid of step $\eta/2$ through 1. The upper test has positive
lower limiting mass using an open interval up to the indicated bound above the essential
infimum. The lower tests at the times $\lfloor aa_0j\rfloor$ with half the slack fail
with probability tending to zero. A one-level rounding difference costs at most
$4M^{-\eta/4}$ in probability for an information increase exceeding $(\eta/4)\log M$, by
summing over the four children.

\subsection{Representatives and strip counts}\label{sec:6.2}

Choose one actual representative $x$ in each retained $k$-square. Give it probability
$\pi_x$ proportional to the empirical square mass. Then for any fixed $C_1$ and every
grid time $a$, also allowing zero,
\begin{equation}\label{eq:6.5}
        M^{-1-\eta}\le\pi_x\ll M^{-1+\eta},\qquad
                       \pi(B(z,C_1\delta^a))\ll M^{-a+\eta}.
\end{equation}
Indeed the disk meets boundedly many squares at $\lfloor ak\rfloor$. The actual site
lists in the chosen $k$-squares are disjoint with sizes $n a_* \pi_x$, where the
retained mass $a_*$ is bounded below. After passing to a subsequence the representative
laws tend to a probability $\tau$ giving every line zero mass, since representatives
move sites by at most $2\delta$ and the limiting law is dominated by a constant times
$\mu$. Throughout the intermediate steps $\eta$ is fixed and all implied constants may
depend on it. Write $d(x,y)=|x-y|^2$.

For any fixed $C_2>0$, except for representative pairs of probability tending to zero,
for all grid times $a$,
\begin{equation}\label{eq:6.6}
 \begin{split}
     \lambda([d(x,y)-C_2\delta^a,d(x,y)+C_2\delta^a])&\le M^{-a/2+3\eta},\\
     \pi\{z\ne x:\angle(y-x,z-x)\le C_2\delta^a\}&\le M^{-a/2+3\eta}.
 \end{split}
\end{equation}
Angles are modulo $\pi$. The negligible diagonal is excluded in angular tests. Mesh
intervals of width $\delta^a$ whose fixed enlargement exceeds the indicated mass number
$O(M^{a/2-3\eta})$ in either test at a given pin, by bounded overlap against the measure
$\lambda$ or the pin's angular law. If failures have positive probability, two
independent pins $x,x'$ have in expectation a positive common $y$ mass of failures by
Cauchy--Schwarz. We may also require $|\det(x-y,x'-y)|$ bounded below by a fixed
positive number for suitable pins and still positive $y$ mass, since a limiting
independent triple from $\tau$ is almost surely noncollinear. A pair of retained
intervals then covers the relevant $y$ by a bounded number of disks of radius
$O(\delta^a)$. For angular intervals intersect transverse strips in the bounded region,
and for squared radii use the inverse in Section~\ref{sec:6.1}. The resulting mass is
$O(M^{-5\eta})$ by \eqref{eq:6.5}, a contradiction. Time zero is trivial for large $M$.
We may impose finitely many fixed enlargements.

For any fixed $C_3$, for all but a vanishing probability of distinct pairs $x,y$, the
number of representatives within $C_3\delta$ of the line $xy$ is at most
\begin{equation}\label{eq:6.7}
                               K=M^{1/2+8\eta}.
\end{equation}
At $x$ restrict $y$ to those passing the angular tests of \eqref{eq:6.6} with
sufficiently large constants. For a third $z$ at distance between $\delta^{a+\eta}$ and
$\delta^a$ from $x$, for $a=0,\eta,\ldots,1-\eta$, the potential $y$ directions lie in
an interval of width $O(\delta^{1-a-\eta})$ around the direction of $xz$. Enlarge the first ring to radius
2. If that interval contains any passing $y$ its mass is $O(M^{-(1-a-\eta)/2+3\eta})$ by
the test at that $y$ with a doubled width. The number of such $z$ is $O(M^{1-a+2\eta})$
by \eqref{eq:6.5}, and sites within $\delta$ number $O(M^{2\eta})$. Thus the expected
count over passing $y$ is $O_\eta(M^{1/2+6\eta})$ at each $x$. Use Markov and
\eqref{eq:6.6}.

\subsection{Lower bound on fine distance windows}\label{sec:6.3}

For fixed $C_4$ sufficiently large, all but a vanishing probability of representative
pairs satisfy
\begin{equation}\label{eq:6.8}
              \lambda([d(x,y)-C_4\delta,d(x,y)+C_4\delta])
                                      \ge M^{-1/2-30\eta}.
\end{equation}
Suppose instead that a positive probability of failures persists. Retain a positive
probability with a fixed lower bound on separation by nonatomicity, and impose
\eqref{eq:6.7} with a sufficiently large constant depending on that lower bound. There
are $\gtrsim M^{2-2\eta}$ such ordered representative pairs. In each product of their
actual site lists there are at most $n M^{-1/2-30\eta}$ numerical squared lengths by
failure of \eqref{eq:6.8}, since all fit within the stated window. Match two ordered
edges in the same product. By Cauchy--Schwarz the total number $J$ of such comparisons satisfies
\begin{equation}\label{eq:6.9}
               J\gtrsim n^3 M^{2-2\eta} M^{-4-4\eta} M^{1/2+30\eta}
                           = n^3 M^{-3/2+24\eta}.
\end{equation}
Use the assignment lines for reversing isometries, with source and image in the same
square. Their allowance is $O(n^2 M^{-1+\eta})$ by \eqref{eq:6.5}, taken at least
$n^{1.98}$ since $M=O(n^{.002})$. The deletion of Section~\ref{sec:2} costs
$O(n^{2.12})$, negligible compared with \eqref{eq:6.9}. Low richness through $2K$ costs
$O(n^3 M^{-3/2+3\eta/2}\log M)$ by \eqref{eq:2.11}.

Each contributing richer motion touches at most $K$ squares in this list. Indeed every
assignment has displacement $O(\delta)$, hence lies within $O(\delta)$ of its reversing
axis. The two separated squares of a comparison constrain that axis to within
$O(\delta)$ of their representative line throughout the bounded region, and
\eqref{eq:6.7} applies. For $m$ agreements with $m>2K$, at least $m^2/(2K)$ ordered
pairs of different agreements are within individual squares, by Cauchy--Schwarz. Summing
over motions these latter pairs cost at most three times the sum of cubes of the square
sizes, by two sources and a first image. Thus all rich comparisons cost
\[
                      O(n^3 K\textstyle\sum_x\pi_x^3)
                          \ll n^3 M^{-3/2+10\eta},
\]
also negligible in \eqref{eq:6.9}. This proves \eqref{eq:6.8}.

\subsection{The intermediate scale}\label{sec:6.4}

Put $r=\sqrt\delta,\ \beta=1000\eta$. We claim that except for a probability tending to
zero,
\begin{equation}\label{eq:6.10}
               \lambda([d(x,y)-r,d(x,y)+r])\ge M^{-1/4-\beta}.
\end{equation}
Suppose a weak subsequential limit of the pair probabilities restricted to failures is
nonzero. It is dominated by $\tau\otimes\tau$. Take $(p_0,c)$ in its support with
distinct coordinates and use Section~\ref{sec:5.2} for the remaining anchors $a,b,d$ and
the patch of $x$ about $p_0$. In this section $d$ as a single letter denotes the fourth
anchor. Choose actual representatives in these patches as anchors so a set of $x$ in the
first patch of probability bounded below fails \eqref{eq:6.10} for $c$ and passes
\eqref{eq:6.8} and the distance tests of \eqref{eq:6.6} at time $1/2$ with all four
anchors. The fixed enlargements in \eqref{eq:6.6} can be chosen after the neighborhoods,
using the uniform derivative bounds. Such choices follow by independently sampling the
ordered pair $x,c$ and the three other anchors. The patch failure has positive lower
probability by weak convergence on open sets, the other three patches have positive
limiting lower mass, and the excluded tests cost $o(1)$ before conditioning.

Use the input and output coordinates $u,v,s=F(u,v),t=G(u,v)$ of Section~\ref{sec:5.2},
all rounded down to mesh $\delta$. Their lists have size at most $K_1=O(M^{1/2+30\eta})$
each by \eqref{eq:6.8} and bounded overlap of enlarged windows around different mesh
entries. An input pair $u,v$ determines $x$ to within $O(\delta)$ by the Lipschitz
inverse. Since at most a bounded number of representatives lie in such a disk, retain
one per input pair for
\[
                           m\gtrsim M^{1-\eta}
\]
records, using \eqref{eq:6.5}. Function values have errors $O(\delta)$ after rounding.

Two records with the same $v$ give a point $(s,t')$ within $O(\delta)$ vertically of the
graph $B_{u,u'}$ of Section~\ref{sec:5}. A specified parameter pair and point permit
only $O(1)$ such record pairs by the derivative $F_v$ bounded away from zero, which
limits the $v$ entries. The number $I$ of distinct incidences between parameter pairs and points therefore satisfies
\begin{equation}\label{eq:6.11}
                             I\gtrsim m^2/K_1\gtrsim M^{3/2-32\eta}.
\end{equation}
There are at most $K_1^2$ parameter pairs and $O(K_1)$ points per
graph to this tolerance, since each $s$ permits only $O(1)$ values of $t'$.

We use two further estimates.
\begin{enumerate}
\item Around any listed $s$ there are at most $O(M^{1/4-\beta+30\eta})$ listed first outputs
within $r/4$. The fine windows from \eqref{eq:6.8} for their witnesses lie inside the
failed window of \eqref{eq:6.10} of a witness for $s$, with bounded overlap.
\item Two points of first-coordinate gap at least $r/4$ lie near at most $O(M^{1/4+33\eta})$
graphs. If one such graph exists, Section~\ref{sec:5} confines all first parameters $u$
to $O(r)$ of its first parameter. Test \eqref{eq:6.6} with a sufficiently large
enlargement about its witness at anchor $a$, then use \eqref{eq:6.8} at all permissible
$u$ entries with bounded overlap. For each $u$ there are only $O(1)$ possible $u'$ by
$G_u$.
\end{enumerate}

Partition each ordered output list into consecutive blocks of size $T=\lceil
M^{1/4-\beta/2}\rceil$, except possibly the last. By monotonicity each graph meets
$O(1+K_1/T)$ product boxes to vertical precision $O(\delta)$. In fact as $s$ increases
both the first block and the block of the exact ordinate change monotonically, extending
extreme ordinate intervals to infinity as needed. Errors of $O(\delta)$ can only include
a bounded number of neighboring blocks by mesh spacing. Thus there are at most
$O(M^{5/4+90\eta+\beta/2})$ graph-box pairs. Let $J$ count ordered pairs of incident points sharing a box and a
graph. Include the choice of graph and allow repetitions. By Cauchy--Schwarz
and \eqref{eq:6.11} we have
\begin{equation}\label{eq:6.12}
                             J\gtrsim M^{7/4-154\eta-\beta/2}.
\end{equation}

By estimate 1 those within $r/4$ in the first coordinate number at most
\[
                       O(K_1^3 M^{1/4-\beta+30\eta})
                               =O(M^{7/4-\beta+120\eta}).
\]
The rest number at most
\[
                       O(K_1^2 T^2 M^{1/4+33\eta})
                               =O(M^{7/4-\beta+93\eta})
\]
by estimate 2, choosing a point and another in its box. The exponent in \eqref{eq:6.12} exceeds the larger of these
two exponents by $\beta/2-274\eta=226\eta>0$. This proves
\eqref{eq:6.10}.

\subsection{Projections of a local configuration}\label{sec:6.5}

Let $N=M^{1/4},\ s_*=\log N/\log(1/r)$. Then $s_*\to cb/2<1$, so $0<s_*\le s_0<1$
eventually with $s_0$ fixed independently of $\eta$. Choose an open patch $X$ and three
pin patches $U,V,W$ at support points of $\tau$, mutually separated with all directions
from $X$ to any two different pin patches uniformly transverse. Shrink to ensure uniform
inverse and coordinate bounds as below. This is possible because every line has zero
mass.

Select one pin in each of $U,V$ for which all but $o(1)$ probability in $X$ passes
\eqref{eq:6.10} with both. For each pin the passing squared distances are covered by
$O(M^{1/4+\beta})$ intervals of length $r$ by bounded overlap. The two-input inverse
therefore covers all but $o(1)$ probability in $X$ by $O(M^{1/2+2\beta})$ mesh squares
of side $r$. Keep their intersections with $X$. Choose one intersection $Q$ with
\begin{equation}\label{eq:6.13}
                              \pi(Q)\gtrsim M^{-1/2-2\beta}
\end{equation}
such that the conditional probability of failure of \eqref{eq:6.6} or \eqref{eq:6.8} on
$Q\times(U\cup V\cup W)$ tends to zero for the required fixed constants. Indeed cells
below a small fixed constant times the bound in \eqref{eq:6.13} cost arbitrarily little
total mass, and the average failure probability tends to zero, so use Markov.

Let $q$ be the square center and $Z=(x-q)/r$ for $x\in Q$. For a pin $y$ we have
\[
            L_y(Z)=2(q-y)\cdot Z=\frac{d(x,y)-d(q,y)}{r}+O(r).
\]
Call pins good when at least 0.99 of the conditional probability on $Q$ passes all the
distance tests and the angular tests at $x$ toward that pin. Almost all mass in each pin
patch is good. Take good $y_U,y_V,y_0$ from the respective patches. Express
$L_{y_0}=a_0' L_{y_U}+b_0' L_{y_V}$, with both coefficients bounded and bounded away
from zero. Put
\[
                  A_0=t_0 L_{y_U},\qquad B_0=t_0(b_0'/a_0') L_{y_V}
\]
for a fixed $t_0>0$ small enough so both coordinates are at most 1 in modulus. For $y\in
W$,
\[
                  L_y=f_y(A_0+u_y B_0),\qquad u_{y_0}=1 .
\]
The $f_y$ and their reciprocals are bounded uniformly for the fixed patches. Shrinking
the patches at the outset puts $1/2\le u_y\le2$, with the slopes uniformly bi-Lipschitz
in the direction modulo $\pi$ from $q$ in this patch. These assertions follow from the
nonsingular fixed linear coordinate change, uniformly for the nearby choices including
$q$.

Take $C'$ the slopes of good $W$ pins with probability $\nu$ obtained by normalizing
their weights. For every interval $I$ of length $r^a$ at grid times $a=0,\eta,\ldots,1$,
\begin{equation}\label{eq:6.14}
                            \nu(I)\ll M^{-a/4+3\eta}.
\end{equation}
From any $x\in Q$ the pins in this interval all lie in an arc of directions of width
$O(r^a)$ by separation and $|q-x|=O(r)$. If there is a passing pin in the interval at
$x$, the angular test \eqref{eq:6.6} at time $a/2$ about that pin bounds the mass of the
whole arc. Integrate in $x$ over $Q$ and use passage on probability at least 0.99 for
each good pin. The total mass of good $W$ pins is bounded below, giving \eqref{eq:6.14}.

For any good pin $y$, using only passing $x$, each interval of width $O(r^a)$ in $L_y$
has at most
\begin{equation}\label{eq:6.15}
                             O(M^{(1-a)/4+33\eta})
\end{equation}
occupied $r$-mesh entries. Indeed their squared distances lie in an interval of width
$O(r^{1+a})$, whose fixed enlargement about a witness has $\lambda$-mass at most
$M^{-(1+a)/4+3\eta}$ by \eqref{eq:6.6} at time $(1+a)/2$. The fine windows from
\eqref{eq:6.8} on one witness of each entry have bounded overlap, since each squared
distance in such a window determines $L_y$ up to $O(r)$. This proves \eqref{eq:6.15} by
division. All constants for the tests may be fixed before selecting $Q$ and the pins
using the uniform patch bounds. Fixed rescalings with bounded nonzero factors and
reciprocals preserve the estimates up to constants.

Take $A,B$ to be the $r$-rounded values of $A_0,B_0$ on the $x$ passing for both
coordinate pins. They are $r$-separated, of size $O(N^{1+132\eta})$ by \eqref{eq:6.15}
at zero and bounded range. Rounding $a$ down to the grid of step $\eta$ in
\eqref{eq:6.14}--\eqref{eq:6.15} gives at interval lengths $r\le l\le1$
\[
              \nu(I)\ll N^{13\eta}l^{s_*},\qquad
              |B\cap I|\ll N^{1+133\eta}l^{s_*}.
\]
For any at most six slopes from $C'$ take witnessing good pins, adding $y_0$ and both
coordinate pins. At least 0.9 of the conditional mass on $Q$ passes all these tests by
the union bound. From \eqref{eq:6.5},\eqref{eq:6.13} we have $\gtrsim
M^{1/2-2\beta-\eta}$ such representatives. Each rounded pair of input coordinates
determines $x$ to $O(r^2)=O(\delta)$ by linear inversion and rescaling. Hence there are
boundedly many representatives per rounded pair, and the resulting graph $G$ on $A,B$ satisfies
\[
                              |G|\gtrsim N^{2-8\beta-4\eta}.
\]
For each chosen slope and for slope 1 the projected sums have $r$-mesh count
$O(N^{1+132\eta})$ by \eqref{eq:6.15} and rounding errors $O(r)$.

Take $\eta\downarrow0$ through the prescribed reciprocals. The limits defining $b$ and
$c$ were chosen before the choice of $\eta$. For each such $\eta$, choose a sufficiently
large member of the corresponding subsequence to absorb fixed constants in these final
estimates by $N^\eta$, with $N\to\infty,\ r\to0$ and the same $s_0<1$. We obtain the
data excluded in Section~\ref{sec:5.1}. This proves \eqref{eq:6.2}, including when
$b=0$.

\subsection{From typical points to all pairs}\label{sec:6.6}

Suppose \eqref{eq:6.1} fails. By rounding up to a dyadic scale, changing the ratio by a
bounded factor, take a subsequence with $\delta\to0,\ \delta\ge n^{-1/1000}$ dyadic and
$q_n(\delta)>\delta^{2-D}$. For the rest of this section use the measure $\lambda$ of
\emph{ordinary} distance labels, still each with mass $1/n$. Write
\[
            \eta=D/10000,\quad \tau=100\eta,\quad h=\delta^\tau,\quad
            \rho=\delta/h,\quad e=\eta/2 .
\]
Choose two open disks a fixed positive distance apart with positive limiting masses. In
each, keep the sites in $\delta$-squares of empirical mass at most $\delta^{2-e}$,
retaining a positive fraction by \eqref{eq:6.2}. For any sufficiently small patch at least one of the two
disks is separated from it by a fixed positive distance. Let $Y$
be the sites retained in such a disk, with their original empirical
weights. Every $O(\delta)$-disk has
$Y$ mass $O(\delta^{2-e})$.

Take a maximal $4\delta$-separated net of the sites. At each center use the disk of
radius $5\delta$. The sum of squared empirical masses of these disks is at least
$q_n(\delta)$, since any site's $\delta$-ball lies within the disk assigned to it by
the net. By packing the disks have bounded overlap and can be colored into boundedly
many disjoint families. Disks of mass below $\delta^3$ cost $O(\delta^3)$ in squared
sum. Using $O(h^{-2})$ patches of radius $h$ and $O(\log(1/\delta))$ dyadic mass
classes, select a disjoint family $A$ with centers in one patch about $o$, masses in
$[\alpha,2\alpha)$ and total mass $a$ satisfying
\begin{equation}\label{eq:6.16}
                              a\alpha\ge\delta^{2-D+2\tau+\eta}.
\end{equation}
Indeed the squared sum retained is at least a constant times
$\delta^{2-D+2\tau}/\log(1/\delta)$, and at most $2a\alpha$. There are $\asymp
a/\alpha\ll\delta^{-2}$ centers. Choose $Y$ as above with separation from $o$ bounded
below.

For each $A$ center $x$, the $Y$ mass failing
\begin{equation}\label{eq:6.17}
             \lambda([|x-y|-C_5\delta,|x-y|+C_5\delta])
                                          \le\delta^{1-\eta}
\end{equation}
is $O(\delta^{\eta-e})$ for any fixed $C_5$. There are $O(\delta^{-1+\eta})$ offending
mesh intervals and each annulus can be covered by $O(\delta^{-1})$ disks of radius
$O(\delta)$. Let $b(x,y)$ count $A$ centers within $C_6\delta$ of the line $xy$, for
another fixed constant. The $j$-th closest other center $w$ has distance from $x$ at
least $c\delta\sqrt j$ by packing. For $w$ to count, $y$ lies within $O(1/\sqrt j)$ of
the line $xw$. This bounded strip is covered by $O(\delta^{-2}/\sqrt j)$ disks of radius
$O(\delta)$, since $j\ll\delta^{-2}$. The $Y$ mass is $O(\delta^{-e}/\sqrt j)$. Summing
and using Markov, every center $x$ has at least a fixed positive mass of $y$ satisfying
\eqref{eq:6.17} and
\begin{equation}\label{eq:6.18}
                           b(x,y)\ll\delta^{-e}\sqrt{a/\alpha}.
\end{equation}

Take a fixed annulus about $o$ with radii bounded above and away from zero containing
$Y$. Partition it into half-open polar boxes of radial width comparable to $\delta$ and
angular width comparable to $\rho$, using equal divisions so even the last boxes have
comparable size. There are $O(\delta^{-2+\tau})$ boxes, each of area $\gtrsim\delta\rho$
and diameter $O(\rho)$. Mark a disk-box product if the box contains a witness $y$ for
\eqref{eq:6.17}--\eqref{eq:6.18} at the disk center $x$. Marking uses a witness in $Y$,
while the upper counts will use all sites in the box. The full distance range in a
product has width $O(\delta)$, since at a pin within $2h$ of $o$ the angular derivative
is $O(h)$ and $h\rho=\delta$. Take $C_5$ large enough for this variation and $C_6$ large
enough for the axis estimate below, depending only on the initial separated regions and
bounds.

The sum of products of full empirical cell masses over marked pairs is $\gtrsim a$.
Boxes of mass below $\delta^{2-\tau+\eta}$ have total mass $O(\delta^\eta)$ and may be
dropped. Select one dyadic class of boxes $B$ with full empirical masses in
$[\beta,2\beta)$, where
\[
                 \beta\gtrsim\delta^{2-\tau+\eta},\qquad
             \sum_{\mathrm{marked}}\mu_n(A_i)\mu_n(B_j)\gtrsim a/\log(1/\delta).
\]
Each marked product has at most $n\delta^{1-\eta}$ physical labels by \eqref{eq:6.17}.
Cauchy--Schwarz inside each product, then summing and using the mass lower bounds, gives
at least
\begin{equation}\label{eq:6.19}
                              a\alpha\beta n^3\delta^{-1+2\eta}
\end{equation}
ordered equal positive comparisons for sufficiently small $\delta$. The extra
$\delta^\eta$ pays for the logarithm and constants.

Use reversing motions with both assignments internal to the corresponding cells. The
total line allowances on the two sides may be taken $2a\alpha n^2$ and $2\beta n^2$ by
the squared mass sums. Both are at least $n^{1.98}$ eventually by \eqref{eq:6.16}, the
lower bound on $\beta$ and the range of $\delta$. The one deletion of $O(n^{2.12})$
comparisons is negligible in \eqref{eq:6.19}, which is $\gtrsim n^3\delta^4$. At motions where the lesser of the two surviving hit counts
is at most $K=\lceil\delta^{-3}\rceil$, \eqref{eq:2.12}
gives a fraction of \eqref{eq:6.19} at most
\[
              O\left(\frac{\delta^{1-2\eta}\log(1/\delta)}
                                    {\sqrt{\min(a\alpha,\beta)}}\right)=o(1)
\]
by the same lower bounds.

At each remaining contributing motion its reversing axis is within $O(\delta)$ of every
touched $A$ center and $O(\rho)$ of every touched $B$ box. This follows from the
perpendicular component of each internal assignment displacement as in
Section~\ref{sec:4}. One marked pair fixes a center $x$ and witness $y$ with these same
bounds and a fixed separation. Thus the axis direction differs from $xy$ by at most
$O(\rho)$, so all touched $A$ centers within $2h$ of $x$ lie within
$O(\delta+h\rho)=O(\delta)$ of $xy$. By \eqref{eq:6.18} their number is at most
$L_A=O(\delta^{-e}\sqrt{a/\alpha})$. All touched $B$ boxes lie within a bounded strip of
width $O(\rho)$. Their number is $L_B=O(\delta^{-1})$ by area. Both counts are $o(K)$.

As in Section~\ref{sec:6.3}, each total richness squared is at most twice the
corresponding cell count bound times the ordered within-cell pairs of agreements. Summed
over the remaining motions, these within-cell counts are $O(n^3a\alpha^2)$ on $A$ and
$O(n^3\beta^2)$ on $B$ by the pin cap and sums of cubes. Cauchy--Schwarz over motions
bounds the total cross count by
\[
                              O(n^3\alpha\beta\sqrt{a L_A L_B}).
\]
Dividing by \eqref{eq:6.19} gives
\[
        O\left(\frac{\delta^{1/2-2\eta-e/2}}{(a\alpha)^{1/4}}\right)
                     \ll\delta^{D/4-\tau/2-9\eta/4-e/2}=o(1)
\]
by \eqref{eq:6.16}. This contradiction proves \eqref{eq:6.1}.

All comparisons in this last section use empirical masses at the selected $\delta$. In
particular the argument requires the polynomial incidence deletion bound and cannot be
obtained by applying a limiting correlation inequality at a moving radius.

\section{Counting nearly collinear triangles at many scales}\label{sec:7}
\running{Nearly collinear triangles}

\subsection{The normalized configuration}\label{sec:7.1}

Suppose for a fixed $C\ge1$ there are arbitrarily large planar sets with at most $C$
times their size in distinct positive distances, no three collinear and no four
concyclic. Call the latter two conditions strictness. By Section~\ref{sec:4} pass to a
subsequence, take positive-proportion subsets and apply similarities to obtain bounded
sets in the unit disk with a weak empirical limit giving zero mass to every line.
Renumber by the subset size $n$ and enlarge $C$ by the fixed reciprocal proportion. The
sets $P$ are still strict and their distinct positive distances form a list $\mathcal D$
of size at most $Cn$.

Put $L=\log(2n)$ and let $\sigma$ be the empirical probability on $P$.
Section~\ref{sec:6} with $D=1/4$ gives
\begin{equation}\label{eq:7.1}
        q(r)=\iint \mathbf{1}_{|x-y|\le r}\,d\sigma(x)d\sigma(y)
                   \ll r^s,\qquad s=7/4,\qquad n^{-1/1000}\le r\le4 .
\end{equation}
All constants below are independent of $n$, but may depend on the sequence. Write
\[
  k(g)=|P\cap gP|,\qquad
  d(U)=\#\{y\in P: |y-U|\in\mathcal D\cup\{0\}\}
\]
for an isometry $g$ and any plane location $U$. A triangle is an ordered triple of
distinct sites of $P$. Write $m(t)$ for the number of triangles with the same three
corresponding lengths as $t$, counting both orientations and $t$ itself. Strictness
implies that each such copy defines a unique isometry from $t$ to that copy.

\subsection{A logarithmic multiplicity bound for most triangles}\label{sec:7.2}

This estimate needs only strictness and the linear bound on the number of distances. For
every fixed $\eta>0$ there exists $C_\eta$ such that
\begin{equation}\label{eq:7.2}
                      \#\{t:m(t)>C_\eta L\}\le\eta n^3.
\end{equation}
Here is the proof. For $0<\theta\le1$ let
\[
          m_\theta(t)=\#\{g:g t\subset P,\ k(g)\ge\theta n\}.
\]
We have uniformly
\begin{equation}\label{eq:7.3}
                   \sum_t m_\theta(t)^{1/4}
                              \ll n^3(1+\log(1/\theta)).
\end{equation}
Indeed fix $t$ with $m_\theta(t)>0$ and select the more numerous orientation among its
maps. Their inverses are a family of at most $3n\le n^2$ isometries of one sign since an
ordered image of the first edge determines such a map. By \eqref{eq:2.5} the union of
their images $g^{-1}P$ has size at least a constant times $n\,m_\theta(t)^{1/4}$. For
reversing maps reflect the input first. For $U\in g^{-1}P$ in this union, $U$ sees the three members of $t$ at allowed distances, and in fact $d(U)\ge k(g)\ge\theta n$, since $gU\in P$ and
$g y\in P$ for every matched source $y$. Thus the sum over $t$ of the union sizes is at
most $\sum_{U:\,d(U)\ge\max(3,\theta n)}d(U)^3$. Summing the first estimate of \eqref{eq:2.4} over dyadic degree
ranges gives an upper bound of $O(n^4(1+\log(1/\theta)))$, proving \eqref{eq:7.3}.

For integers $j\ge J$ the number of triangles with $m_{2^{-j-1}}(t)>2^{j/2}$ at any such
$j$ is at most
\[
                           O\left(n^3\sum_{j\ge J}(j+2)2^{-j/8}\right).
\]
Choose a fixed $J$ making this less than $\eta n^3/2$ and also $\sum_{j\ge
J}2^{-j/2}<1/4$. For every remaining $t$, called good, the total of $k(g)$ over
$gt\subset P,\ k(g)\le2^{-J}n$ is at most
\[
                 \sum_{j\ge J}2^{-j}n\,m_{2^{-j-1}}(t)< n/4
\]
by dyadic subdivision. Thus at least $n/2$ fourth sites $w$ distinct from $t$, for large
$n$, have the following property. Every isometry taking the entire ordered quadruple
$(t,w)$ into $P$ has $k(g)>2^{-J}n$. The number of such maps is at most a constant
$B_\eta$ by \eqref{eq:2.7}. This is a bound for quadruples with the chosen source
triangle and fourth site. The motion used next to make a record is allowed to send the
fourth site outside $P$.

For every good $t$, every isometry $g$ with $gt\subset P$, and every such fourth site
$w$, record the ordered quadruple $(gt,gw)$. The last entry need not belong to $P$.
There are at most $\sum_{U:\,d(U)\ge3}d(U)^3=O(n^4 L)$ distinct records by \eqref{eq:2.4},
using $U=gw$. Each has multiplicity at most $B_\eta$. Fix one preimage $t,w,g$. For any
other $t',w',g'$ in the fiber, the map $g'^{-1}g$ takes $(t,w)$ to $(t',w')$ inside $P$.
It is one of the bounded list just proved and determines $g',t',w'$ uniquely with the
first preimage fixed. Hence
\[
                              \sum_{t\ {\mathrm{good}}}m(t)\ll_\eta n^3 L .
\]
Markov on this sum and the bound on nongood triangles prove \eqref{eq:7.2}. This counts
typical triangle multiplicities before any flatness constraint is imposed. The second
argument with a fourth site in Section~\ref{sec:7.5} will use a different bound on the
size of a fiber.

\subsection{Distance windows and narrow strips}\label{sec:7.3}

We use the following consequence of \eqref{eq:7.1}. Any interval of length $\ell\ge
n^{-1/1000}$ has ordinary pair-distance probability $O(\ell)$. To verify it put
$r_0=n^{-1/1000}$. Smooth $\sigma$ by a rescaled smooth probability bump supported
within radius $r_0/100$ to obtain density $\rho$. Its correlation satisfies the bound
$O(r^s)$ at every scale. Above $r_0$ use \eqref{eq:7.1} at twice the radius, and below
it the initial pair must have distance at most $2r_0$ and the smoothing difference has
density $O(r_0^{-2})$. Thus the bound there is $O((r/r_0)^2 r_0^s)$.

Use the Fourier convention $e^{-2\pi i x\cdot\xi}$. Majorizing by a Gaussian and
inverting gives
\[
         \int_{|\xi|\le R}|\widehat\rho(\xi)|^2\,d\xi
               \ll R^2\iint e^{-cR^2|x-y|^2}\rho(x)\rho(y)\,dx\,dy
               \ll R^{2-s} \quad(R\ge1)
\]
by the correlation estimate on dyadic shells. The ordinary pair-distance density at
$0<t\le4$ is, by inversion of the difference density and polar integration,
\[
       2\pi t\int_{\mathbb R^2}|\widehat\rho(\xi)|^2
                    \int_{S^1} e^{2\pi it\omega\cdot\xi}\,d\omega\,d\xi ,
\]
with uniform probability $d\omega$. The direction average is
$O(\min(1,(t|\xi|)^{-1/2}))$. For $t|\xi|>1$ remove arcs of length $(t|\xi|)^{-1/2}$
about the two stationary directions, and integrate by parts elsewhere, splitting where
the phase derivative changes monotonicity. Both boundary and integral costs are bounded
by a constant times the reciprocal minimum phase derivative on the remaining pieces. The
dyadic terms at frequency $R$ are $O(t^{1/2} R^{3/2-s})$, summable since $s>3/2$, and
the unit disk costs $O(1)$. This proves uniform boundedness. Enlarge the original
interval by $r_0/50$ on both ends to return to the empirical law.

For any fixed $A\ge1$ and $\ell\ge r_0$ it follows that
\begin{equation}\label{eq:7.4}
              \mathbb E_{x,y}\#(\mathcal D\cap
                    [|x-y|-A\ell,|x-y|+A\ell])\ll_A n\ell
\end{equation}
by summation over the distinct labels. Here $x,y$ are independent uniform sites.

Use widths $h$ of the form $4^{-j}$ with integer $j$ and
\begin{equation}\label{eq:7.5}
                         n^{-1/2500}\le h\le n^{-1/5000}.
\end{equation}
There are $\asymp L$ widths. In particular $h^2\ge r_0$. We construct a weight on
separated flat triangles at each such width with uniform bounds.

Write $f_x=(2h)^{-1}\mathbf{1}_{|x\cdot\omega-u|\le h}$ and $F=\int f_x\,d\sigma(x)$,
using the same direction probability and Lebesgue measure in $u$ as strip parameters. We
have $\int f_x f_y\ll1/\max(h,|x-y|)$, by restricting directions to
$|(x-y)\cdot\omega|\le2h$ and using the $u$ support. Thus $\int F=1,\ \int F^2=O(1)$ by
\eqref{eq:7.1}, with close pairs below $b$ contributing $O(b^{s-1})$ to the second
moment for $h\le b\le1$. Use dyadic summation and charge all radii below $h$ at
$q(h)/h$. For a fixed large $B$, $\int_{F\le B}F\ge1/2$. Since $u$ support is bounded,
H\"older gives $\int_{F\le B}F^3\gg1$. A small fixed $b>0$ permits excluding triples
with some pair of distance below $b$ at cost at most half this lower bound, using the
close-pair estimate and bounding the third average by $B$. Define
\[
      W_h(x,y,z)=h\mathbf{1}_{\min(|x-y|,|y-z|,|x-z|)\ge b}
                                  \int_{F\le B} f_x f_y f_z.
\]
Then uniformly
\begin{equation}\label{eq:7.6}
          \sum_{x,y,z}W_h\gg h n^3,\qquad W_h\ll1,\qquad
                             \sum_z W_h(x,y,z)\ll hn .
\end{equation}
The last two estimates use the pair integral at separation $b$ with $f_z\le1/(2h)$ or
$F\le B$. The support lies in strips of width $2h$, with the third point at distance
$O_b(h)$ from the line of the first two by separation and bounded diameter. Projection
along such a strip also shows one of the three lengths is the sum of the others to
within $12h^2/b$, since each differs from the absolute projected gap by at most
$4h^2/b$.

\subsection{Disjoint lists of congruent triangles}\label{sec:7.4}

Put $K=\sqrt L,\ c=1/10000$. For every dyadic integer $D\le n,\ D\ge K/2$, set
$R_D=D^{-c}$. These satisfy $R_D\ge n^{-c}\ge h$ for every $h$ of \eqref{eq:7.5}. Call a
label $r$ regular if, simultaneously at all these $D$,
\begin{equation}\label{eq:7.7}
            \#(\mathcal D\cap[r-3R_D,r+3R_D])
                               \le n R_D D^{c/16}.
\end{equation}
The fraction of ordered pairs with nonregular positive labels is $o(1)$. This follows
from \eqref{eq:7.4} and Markov by summing $O(D^{-c/16})$ over dyadic $D\ge K/2$.

At each $h$ require on the first edge of an ordered triangle $(a,b',z)$ that its length
$r$ pass
\begin{equation}\label{eq:7.8}
       \#(\mathcal D\cap[r-200h^2/b,r+200h^2/b])\le C_4 n h^2 .
\end{equation}
This fails on at most $O_b(1/C_4)$ of all pairs by \eqref{eq:7.4}. For triangles of
positive weight satisfying \eqref{eq:7.8}, the number of ordered triples of lengths is
\begin{equation}\label{eq:7.9}
                                   O(h^2 n^3).
\end{equation}
Given the second and third lengths, the first belongs to an interval of radius $12h^2/b$
about their sum or absolute difference. If either interval contains any passing first
length, \eqref{eq:7.8} at that value bounds the count in the entire interval.

Require also that the triangle admit at least $n/2$ fourth sites $w$ distinct from its
three entries with
\begin{equation}\label{eq:7.10}
             |w-a|,\ |w-b'|,\ |w-z|\text{ regular},\qquad
                                   m(a,b',w)\le C_\eta L.
\end{equation}
Indeed exclude sites with more than $n/10$ nonregular partners, costing $o(n)$ sites.
Exclude first pairs with more than $n/10$ bad extensions in \eqref{eq:7.2}, costing at
most $10\eta n^2$ pairs. The remaining triangles satisfy \eqref{eq:7.10} by a union
bound for large $n$. These restrictions, including \eqref{eq:7.8}, cost at most
$O((o(1)+\eta+1/C_4)h n^3)$ in total weight by the pair and site bounds of
\eqref{eq:7.6}, uniformly in $h$. Fix $\eta$ sufficiently small and $C_4$ sufficiently
large. The upper bound on each weight gives at least $c_5 h n^3$ eligible triangles for
one fixed $c_5>0$ at every width.

Take widths in increasing order. At each choose precisely $\lfloor c_5 h n^3/2\rfloor$
eligible ordered triangles not previously chosen. This is possible since the preceding
widths sum to at most $h/3$. Group the chosen triangles at that scale by their ordered
lengths and orientation sign. There are $O(h^2 n^3)$ such classes. Divide each into
blocks of size $\lfloor c_6/h\rfloor$, discarding incomplete blocks. The incomplete blocks contain at most $O(c_6 h n^3)$ triangles,
since there are $O(h^2n^3)$ classes. For sufficiently small fixed
$c_6>0$, at least a fixed fraction of the chosen triangles remain. Take all
ordered pairs of different triangles within a block. We get $\gg n^3$ comparisons per
width, and hence $\gg n^3 L$ in total. Every comparison is between congruent ordered
triangles of the same orientation and specifies its unique direct motion. No ordered
triangle pair repeats, and each target ordered triangle belongs to a single width.

Among all these comparisons, those with $k(g)<K$ number at most $3n^3 K=o(n^3 L)$. There
are at most $3n^3$ ordered equal first-edge comparisons, each determines a direct $g$
and there are fewer than $K$ choices of a matched third source at such $g$. This bound
is for the \emph{combined} list, using the absence of repetitions. Retain the $\gg n^3
L$ comparisons with $k(g)\ge K$.

\subsection{Counting the images of a fourth site}\label{sec:7.5}

For each retained comparison $(a,b',z)\mapsto(x,y,z')$ of motion $g$, and each $w$ in
\eqref{eq:7.10}, form the record
\[
                                  (U,x,y,z'),\qquad U=gw .
\]
There are $\gg n^4 L$ records counting multiplicity. The location $U$ sees at least
$k(g)$ matched targets at distances in $\mathcal D\cup\{0\}$ since $w$ is a site. Thus
$d(U)\ge K$. The three specified radii are regular by \eqref{eq:7.10}. Furthermore $z'$
lies within $O_b(h)$ of the line $xy$ and $|x-y|\ge b$.

Each record has multiplicity at most $C_\eta L$. Indeed any preimage $(a,b',w)$ must
have the ordered length type of $(x,y,U)$, and the existence of one such preimage
implies that this type occurs at most $C_\eta L$ times in $P$ by \eqref{eq:7.10}. Each
possible preimage uniquely specifies the direct map and then $z=g^{-1}z'$. The resulting ordered pair of triangles was used at most once
over \emph{all} widths, by disjoint selection in Section~\ref{sec:7.4}. This proves the fiber bound even when
$U$ is outside $P$. Consequently the count of \emph{distinct records} is $\gg n^4$.

We now prove it is $o(n^4)$. For a dyadic $D$ in Section~\ref{sec:7.4} consider
locations with $D\le d(U)<2D$ in our count, taking $R=R_D$. By the first bound of
\eqref{eq:2.4} applied at $D$,
\begin{equation}\label{eq:7.11}
                        \sum_U d(U)^3\ll n^4,\qquad
                        \sum_U d(U)\ll n^4/D^2
\end{equation}
over this range. The important point is that the third moment costs no logarithm on one
range.

Partition the unit disk by half-open squares $B$ of side $R$. Let $a_B=|P\cap B|$ and
$d_B(U)$ count centers in $B$ whose distance to $U$ is a regular label. The list of
circles for $B$ has size $O(n a_B)$. At most two circles pass through any two distinct
locations by the perpendicular bisector and strictness. Intersecting circles in $B$ have
radii differing by less than $2R$. Fixing the two centers and one radius, \eqref{eq:7.7}
bounds the choices for the other. Thus at most $O(n^2 a_B^2 R D^{c/16})$ circle pairs
intersect.

Apply the restricted crossing bound of \eqref{eq:2.2} to each square's list on dyadic
richness ranges up to $\min(a_B,2D)$. For bounded degrees charge $\sum_U d(U)$ after
summing over $B$. We obtain
\begin{equation}\label{eq:7.12}
 \begin{split}
       \sum_U\sum_B d_B(U)^3
          &\ll n^4/D^2
             + n^2 R D^{c/16}\log(2D)\sum_B a_B^2 + n\sum_B a_B^3\\
          &\ll n^4 R^{3s/2}.                                         
 \end{split}
\end{equation}
The last term of the first line comes from summing $O(n a_B/j)$ against dyadic $j^3$ up
to $a_B$. For the second line use $\sum a_B^2\ll n^2 R^s$ by \eqref{eq:7.1}, hence $\max
a_B\ll nR^{s/2}$. Also $1+s-3s/2=1/8$, so $R^{1/8}D^{c/16}\log(2D)$ is bounded. Finally
$D^{-2}\le R^{3s/2}$.

For fixed $U$ take $x,y$ among at most $d(U)^2$ ordered pairs. In \emph{all} the widths
together every possible $z'$ is within $O_b(R)$ of their line, since $h\le R$. Thus it
belongs to at most $O_b(1/R)$ possible squares. In each square its distance to $U$ must
be regular. H\"older gives at most
\[
                           O_b(R^{-2/3})(\sum_B d_B(U)^3)^{1/3}
\]
third choices. By H\"older over $U$, \eqref{eq:7.11}--\eqref{eq:7.12} bound the count of
distinct records in this range by
\begin{equation}\label{eq:7.13}
                            O(n^4 R^{s/2-2/3})
                              =O(n^4 D^{-5c/24}).
\end{equation}
Summing over dyadic $D\ge K/2$ gives $O(n^4 K^{-5c/24})=o(n^4)$, contradicting the lower
bound. There is no factor for the number of widths in \eqref{eq:7.13}, since the count
is of distinct ordered records and the same coarse strip covers every allowed width.

\subsection{Conclusion of the proof}\label{sec:7.6}

This contradiction proves Theorem~\ref{thm:main}. In fact
Sections~\ref{sec:2.1}--\ref{sec:2.4} of the motions argument together with
Sections~\ref{sec:7.1}--\ref{sec:7.5} exclude a fixed linear distance bound as soon as
the spatial estimate \eqref{eq:7.1} here is known in some bounded chart of a positive
fraction of the sites. For a lower endpoint $n^{-\alpha}$ with $0<\alpha\le 1/1000$,
one may instead use widths between $n^{-2\alpha/5}$ and
$n^{-\alpha/5}$, with $c=\alpha/10$. Then $h^2\ge n^{-\alpha}$
and $R_D\ge h$ still hold.
What is used is a range of widths of length proportional to $\log n$ on a logarithmic
scale.

\section{Consequences for multiplicities}\label{sec:applications}
\running{Crescent configurations}
For $d\in\mathcal D(P)$ let $m_d$ count \emph{unordered} pairs at distance
$d$. Then
\begin{equation}\label{eq:pairs}
  \sum_{d\in\mathcal D(P)}m_d=\binom n2 .
\end{equation}
A planar crescent of positive size $n$ is a set in general position with
multiplicities $1,2,\ldots,n-1$ in some order. The lengths need not
increase with the multiplicities \cite[pp.~53--54]{E83}. Requiring
each of these multiplicities to occur already uses the whole sum
in \eqref{eq:pairs}. Consequently $D(P)=n-1$.

\begin{corollary}[Eventual nonexistence in problem 217]\label{cor:crescent}
There are only finitely many positive sizes of planar crescents.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main} with $C=1$. This excludes even
$D(P)\le n-1$ for $n\ge N(1)$, as anticipated in \cite[p.~168]{E87}.
\end{proof}

Wang \cite[Theorems 1.1 and 1.2]{W} proposes both this conclusion
and an interval estimate on repeated multiplicities. The latter asks for
some absolute $c>0$ and, for each sufficiently large configuration,
an integer interval $[a,b]$ containing the multiplicities of at least
$b-a+1+cn$ distance classes. The argument below obtains a fixed
choice of endpoints for each $n$ and allows \emph{every} fixed $c>0$.
\begin{corollary}\label{cor:interval}
Uniformly for $n$-point sets in general position,
\[
 \frac{\#\{d\in\mathcal D(P):1\le m_d\le n\}-n}{n}
 \longrightarrow +\infty .
\]
\end{corollary}
\begin{proof}
By \eqref{eq:pairs}, at most $\binom n2/(n+1)<n/2$ distances have
multiplicity larger than $n$. The ratio in the display is therefore
at least $h(n)/n-3/2$.
\end{proof}
Among the classes with $m_d\in[1,n]$, at most $n$ can be kept
with pairwise different multiplicities. Put $M(P)=|\{m_d:d\in\mathcal D(P)\}|$. The minimum number of
\emph{distance classes} to delete to leave different multiplicities
is $D(P)-M(P)$, by keeping one class per value. Writing $A(P)$
for the number of classes in the interval, we have
\[
 D(P)-M(P)\ge A(P)-n>cn
\]
eventually for each fixed $c>0$. This includes the deletion
conclusion of \cite[Theorem 1.2]{W}. A single linear excess there
would not yield the limit in Theorem~\ref{thm:main} by this count.

\subsection{A witness and the remaining question}
For clarity we give a direct check of Pal\'asti's example
\cite{Pal}, using the coordinates in \cite[Fig.~1]{Burt}.
Take the points $(\sqrt3\,u/2,v/2)$ in the order
\[
 (u,v)=(0,2),(2,0),(4,0),(5,5),(3,9),(1,7),(3,7),(2,4).
\]
The pair $ij$ has squared distance
$\big(3(u_i-u_j)^2+(v_i-v_j)^2\big)/4$. The table groups all pairs.
The drawing shows the four pairs at squared distance $3$.
\begin{center}
\begin{minipage}[c]{.36\linewidth}
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(144,141)(-20,-16)
\linethickness{0.45pt}
\put(41.57,0){\line(1,0){41.57}}
\put(20.785,84){\line(1,0){41.569}}
\qbezier(20.785,84)(31.177,66)(41.57,48)
\qbezier(62.354,84)(51.962,66)(41.57,48)
\put(0,24){\circle*{4.4}}
\put(41.57,0){\circle*{4.4}}
\put(83.14,0){\circle*{4.4}}
\put(103.923,60){\circle*{4.4}}
\put(62.354,108){\circle*{4.4}}
\put(20.785,84){\circle*{4.4}}
\put(62.354,84){\circle*{4.4}}
\put(41.57,48){\circle*{4.4}}
\small
\put(-9,24){\makebox(0,0){1}}
\put(41.57,-10){\makebox(0,0){2}}
\put(83.14,-10){\makebox(0,0){3}}
\put(113,60){\makebox(0,0){4}}
\put(62.354,118){\makebox(0,0){5}}
\put(11,84){\makebox(0,0){6}}
\put(72,84){\makebox(0,0){7}}
\put(41.57,38){\makebox(0,0){8}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.63\linewidth}
\centering\small
\renewcommand{\arraystretch}{1.26}
$\displaystyle
\begin{array}{ccl}
 \toprule
 m_d&d^2&\text{pairs}\\ \midrule
 1&1 &57\\
 2&19&15,\ 36\\
 3&21&14,\ 25,\ 35\\
 4&3 &23,\ 67,\ 68,\ 78\\
 5&4 &12,\ 18,\ 28,\ 47,\ 56\\
 6&7 &16,\ 34,\ 38,\ 45,\ 48,\ 58\\
 7&13&13,\ 17,\ 24,\ 26,\ 27,\ 37,\ 46
\\ \bottomrule
\end{array}$
\end{minipage}
\end{center}
For each point form the row $(1,u,v,3u^2+v^2)$. For $r=3,4$ take
each increasing $r$-tuple of row indices and the first $r$ columns.
The minima of the absolute determinants over the $56$ triples and
$70$ quadruples are $2$ and $16$, respectively. These are the usual
line and circle tests after nonzero column scalings.

By Corollary~\ref{cor:crescent} the set of admissible sizes is finite.
This example shows it is nonempty, so it has a maximum $m\ge8$.
Eight is the largest example known to this project.
For classification results see Chen et al.~\cite{Chen}.
Wang \cite{W9} reports a computational exclusion at nine.
For example, the subset $\{6,7,8\}$ above is equilateral and
fails the crescent condition at size three. Thus the condition
is not hereditary, and an exclusion at one size gives no induction.
Determining $m$ and listing all admissible sizes remain outside the
conclusions of this paper.

\section{Correspondence with the formal proof}\label{sec:formal}
\running{Formal statements}
The following is a guide to the separate Lean~4 proof. It describes
how the checked statements relate to the preceding mathematical
argument. We distinguish the two proofs because some intermediate
lemmas and exponents differ.

\subsection{The target and its hypotheses}
The module \ax{Question98} imports only Mathlib. It defines the plane as
$\mathbb R^{\{0,1\}}$ with its Euclidean norm. The predicate
\ax{generalPosition} quantifies over three pairwise distinct members
of $P$ for the line condition, and over every four-element subset for
the circle condition. In this plane a cospherical set of four distinct
points lies on a positive-radius circle. The center need not belong
to $P$. The image of the ordered off-diagonal under distance omits
zero and counts each length once. Swapping endpoints pairs the two
orientations without fixed points, so dividing the size of a distance
fiber by two gives $m_d$.

The natural-number infimum in \ax{Question98.h} is attained at every
size. In Lean a witness is supplied by $(t,t^2)$ for $1\le t\le n$.
A line meets the parabola at most twice. Substitution into a circle
equation gives a monic quartic with zero cubic coefficient, which
cannot have four distinct positive roots. At $n=0$ the empty set
witnesses $h(0)=0$. Division at this one index has no effect on the limit.

The module \ax{QuestionCheck} proves by reflexivity that both
the minimum function and the set of sizes agree with the proof's definitions.
Its declaration \ax{answer} is a direct application of
\ax{Astra98Verify.erdos\_98}.
The theorem \ax{pointwise} gives the strict inequality of
Theorem~\ref{thm:main} for every real $C$, including nonpositive $C$.
The module \ax{CountOnly} specializes to $C=1$ and uses only the
distance count in the crescent definition. This proves the eventual
impossibility variant of problem 217 in \cite{FC}. The request there for the exact set of sizes is a separate question.

For a second comparison, \ax{PublicTypes} restates the relevant
definitions at the revision cited in \cite{FC}, using local names
and the ordinary Euclidean plane. The module \ax{Compare} checks
the position predicate, lengths, multiplicity, minimum and size
set against \ax{Question98} by reflexivity, and applies the proofs
to the two target propositions. These checks use a transcription.
The external repository is not imported.

\subsection{How the spatial hypothesis is discharged}
A failure of the limit gives arbitrarily large counterexamples at one
fixed positive integer cap $C$. The formal proof first maximizes
$4C|S|-D(S)$ over $S\subseteq P$. Comparing with $P$ shows that
$|S|\ge3|P|/4$ and $D(S)\le C|S|$. Comparing with $S\setminus U$
bounds the number of lost labels by $4C|U|$. Indeed, $4C|S|-D(S)\ge 3C|P|$, and for any $U\subseteq S$,
\[
 4C|S|-D(S)\ge 4C(|S|-|U|)-D(S\setminus U)
 \quad\Longrightarrow\quad
 D(S)-D(S\setminus U)\le 4C|U|.
\]
This argument uses maximality of $S$ and makes no such assumption
on later subsets.

The formal argument extracts a positive fraction in the unit disk
satisfying a determinant test. For each integer $K>0$ some fixed $d>0$
eventually gives
\[
 K\#\{(x,y,z)\in P^3:|\det(y-x,z-x)|\le d\}\le n^3 .
\]
Here $n$ is the current population size. This conclusion also follows
from the limit giving zero mass to lines in Section~\ref{sec:4}, by continuity from
above at zero and weak convergence of the product measures. The Lean
proof obtains the needed test directly. The key declaration is
\ax{Astra98Diffuse.diffuseInput}.

The moving-scale argument, including the finite projection estimates,
then gives constants $A$ and cutoffs $H$ with $n<(H+1)^{10000}$ and
\[
 j^7\bigl(\#\{(x,y)\in P^2:|x-y|\le1/j\}\bigr)^4
       \le (An^2)^4 \qquad(1\le j\le H,\ j\in\mathbb N).
\]
This uses exponent $7/4$ over a shorter range than
Section~\ref{sec:6}. The formal proof uses discrete frequency estimates,
allows the triangle lists at different widths to overlap, and charges
each comparison only once by summing dyadic thresholds. It fixes a
large degree cutoff before the final size threshold. These changes still
give the contradiction from counting images of a fourth point.
If the retained fraction is at least $1/m$, the chart argument uses
the cap $Cm$ so the conclusion transfers to the original population.

In \ax{LeanProofs.Astra98Verify.Solution}, the proof of
\ax{spatialInput} supplies the hypothesis of
\ax{erdos98\_of\_spatial}. The resulting limit theorem has no open
geometric premise. The existence of an eight-point example enters
the greatest-size theorem after finiteness. It plays no role in
the limit theorem.

\subsection{What has been checked}
The formal source and local proof exports use Lean 4.36.0-rc2 and
the corresponding pinned Mathlib revision. The axiom reports for the
main results use only \ax{propext}, \ax{Classical.choice} and
\ax{Quot.sound}. The project has checked exports with the Lean
checker in two modes and with Nanoda. These are checks of proof
terms with specified types. The interpretation of those types, the
written proof and the comparison with other work require mathematical
judgment. The module \ax{Interval} derives the interval estimate from the
uniform theorem. The declaration \ax{Multiplicities.excess} gives more than
$n+cn$ classes on $[1,n]$ for every fixed real $c$ and all sufficiently
large $n$. The two declarations \ax{MatchQuestions.window} and
\ax{MatchQuestions.repeated} give the interval and deletion conclusions
in the notation of the comparison.

\para{Reading the proof files}
Begin with \ax{Question98.lean}, which states the questions independently
of the proof. In \ax{QuestionCheck.lean}, compare \ax{answer} with
\ax{pointwise} and \ax{finite\_sizes} with \ax{maximum}. In the first
pair the difference is between a limit of minima and a uniform
inequality. In the second, the extra ingredient is the witness at eight.
The proof files and instructions for reproducing the checks form a
separate supplement.

\section*{Acknowledgments}
The treatment of concentration on lines, the tree of scales,
distance sequences and the use of three anchors draw on ideas in
\cite{Pinned}, also cited by Wang \cite[reference 30]{W}. The arguments
needed here have been given above.
I thank Yuda Chen for his assistance during the preparation of this article.

\end{document}